\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage{enumitem,needspace,calc}
\usepackage{booktabs,array,longtable}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\setlist[enumerate,1]{label=\arabic*.,leftmargin=2.2em}
\setlist[itemize]{leftmargin=1.6em}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\newcommand{\real}[1]{#1}
\allowdisplaybreaks

\makeatletter
\renewenvironment{thebibliography}[1]{\section{References}\begin{itemize}[label={},leftmargin=1.6em,itemindent=-1.6em,labelsep=0pt]\small\tightlist\def\@listctr{enumiv}}{\end{itemize}}
\makeatother
\hypersetup{pdftitle={Kohn--Sham potentials of Coulomb molecules at fractional electron number},pdfauthor={Victor Amin}}
\title{Kohn--Sham potentials of Coulomb molecules at fractional electron number}
\author{Victor Amin\thanks{Correspondence: \href{mailto:victor.amin@ncis.org}{victor.amin@ncis.org}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Density-functional theory describes electron transfer through ensembles of integer-electron states, whose mean electron number varies continuously. We ask when such an ensemble has a ground state, and whether noninteracting electrons can reproduce its density. For molecules with fixed nuclei and Coulomb interactions, a ground ensemble exists at every positive mean up to the last strictly bound electron count. Beyond this count the energy stays constant, and a minimum exists precisely when a ground state at threshold has an integer count at or above the mean. Whenever the minimum is attained, even at the ionization threshold, the spin-summed ground density is continuous and positive everywhere. A local scalar Kohn--Sham potential reproduces it, is unique up to a constant among locally integrable potentials with semibounded, closable energy forms, and has only the nuclear Coulomb poles. The usual classes of potentials are too small. For three protons far apart on an equilateral triangle, we construct a ground density at each mean in an open interval below three whose potential is essentially unbounded outside every ball that contains the nuclei. No potential with an absolute infinitesimal form bound represents this density, which excludes the Lieb and global Kato classes.

In the binding regime a line of negative slope supports the integer energies from below. Apart from the vacuum, it touches them only at strictly bound counts, whether or not the energies are convex. The proof of positivity at an attained threshold uses a minimizing sequence that loses electrons to infinity: an escaping sequence with a density zero gives a smaller ground state with the same zero. To find the potential, we vary the density in proportion to itself and let its mass change. The occupations of the resulting orbitals can be rounded, so that determinants with the two electron counts next to the mean suffice, even when the interacting ensemble skips one of them. In the stretched trimer, the leading amplitude for removing an electron cancels along a surface far from the nuclei. The density has a narrow minimum there, and an occupied orbital must vary rapidly across it.
\end{abstract}
\section{1\enspace Introduction}

Electrons move between molecules according to the energy that each gains or loses. Density-functional theory describes this transfer by a continuous variable, the mean electron number of an ensemble of integer-electron states (Perdew, Parr, Levy, and Balduz 1982). The straight segments of the energy curve between integers, and the possible jump of the exchange--correlation potential at an integer, are exact conditions on approximate functionals. They bear directly on predicted ionization energies, electron affinities, and gaps (Perdew and Levy 1983; Sham and Schlüter 1983; Stein et al.~2012). These conditions presuppose two things: that a ground ensemble exists at a fractional mean, and that noninteracting electrons in one local potential reproduce its density (Kohn and Sham 1965).

Three main results answer these questions for Coulomb molecules with fixed nuclei and show why the usual potential classes are too small:

\begin{enumerate}
\tightlist
\item
  \textbf{Attainment.} The last strictly bound electron count separates two regimes. At every positive mean up to and including this count, a ground ensemble exists. Beyond it the energy stays constant, and a ground ensemble exists precisely when some integer count at or above the mean has a ground state at threshold.
\item
  \textbf{Representation.} Every attained ground ensemble has a continuous, everywhere-positive spin-summed density, including at a threshold. One locally square-integrable scalar potential reproduces it and is unique up to a constant in the class \(\mathcal C\) of locally integrable potentials with semibounded, closable energy forms. Even at threshold it equals the bare nuclear attraction plus a locally bounded function and is smooth away from the nuclei.
\item
  \textbf{Obstruction.} A stretched equilateral hydrogen trimer, with three widely separated protons and a mean electron number just below three, has ground densities that no potential in the Lieb or global Kato class reproduces. Each is reproduced by a potential that is essentially unbounded outside every ball that contains the nuclei.
\end{enumerate}

In other words, at a given mean one local potential reproduces the density of the whole ground ensemble, even when the ensemble mixes several charge states, but this potential need not stay within the usual classes. The obstruction comes from a region where there is almost no charge. In the neutral trimer, the leading amplitude for removing an electron cancels along a surface far from the molecule, and the density has a narrow minimum there. To minimize the kinetic energy, noninteracting electrons must occupy an orbital that varies sharply across this minimum. An electron is almost never found in this region, yet it determines which potentials the exact theory must admit.

\subsection{1.1\enspace A fractional electron number is the mean of an ensemble}

The nuclei are fixed at distinct points \(R_a\), with charges \(Z_a>0\) for \(a=1,\dots,M\), where \(M\ge1\), and total charge \(Z=\sum_aZ_a\). In atomic units the Hamiltonian of \(n\) electrons is
\[
H_n=\sum_{j=1}^n\left(-\tfrac12\Delta_j-V(x_j)\right)+\sum_{j<k}\frac1{|x_j-x_k|},
\qquad V(x)=\sum_a\frac{Z_a}{|x-R_a|}.\tag{1}
\]

Wavefunctions are antisymmetric, including spin, and have finite kinetic energy. The repulsion of the nuclei does not depend on \(n\) and is omitted. Let \(E_n\) be the least energy of \(n\) electrons, with \(E_0=0\). We call a count \(n\ge1\) \emph{strictly bound} if removing an electron costs energy, \(E_n<E_{n-1}\).

A molecule that exchanges electrons with its surroundings has \(n\) electrons with a probability \(p_n\). Its state is a \emph{normal Fock ensemble}, a countable probability mixture in the direct sum of the \(n\)-electron spaces, including the vacuum. The probabilities sum to one, and the mean \(N=\sum_n np_n>0\) need not be an integer. If \(\Gamma_n\) is the normalized conditional state at count \(n\), the energy is
\[
\mathcal E(\Gamma)=\sum_{p_n>0}p_n\operatorname{Tr}(H_n\Gamma_n).\tag{2}
\]

There is a common constant \(c\) such that \(H_n+cn\) is nonnegative for each \(n\). The shifted sum therefore has a definite nonnegative value, possibly infinite, and subtracting the finite number \(cN\) gives (2). Coherences between different counts affect neither the energy, the mean, nor the density, because these observables preserve the electron number. A \emph{ground ensemble} minimizes (2) at its mean. Its density, summed over spin, integrates to \(N\).

For noninteracting electrons we keep the class of potentials \(\mathcal C\) of the companion article on integer electron numbers (Amin 2027a). A real scalar potential \(v\) gives an orbital \(f\) the energy
\[
q_v(f)=\tfrac12\int|\nabla f|^2+\int v|f|^2.\tag{3}
\]

The class \(\mathcal C\) consists of the potentials that satisfy three conditions:

\begin{enumerate}
\tightlist
\item
  \textbf{Local integrability.} Every smooth orbital of compact support has a finite energy.
\item
  \textbf{A lower energy bound.} The energies (3) of normalized smooth orbitals of compact support are bounded below.
\item
  \textbf{Closability.} A sequence of these orbitals that goes to zero in \(L^2\) and is Cauchy in the energy norm has energy tending to zero. The energy norm comes from adding a constant to the potential so that \(q_v\) is positive.
\end{enumerate}

The closure of the form (3) then defines a self-adjoint Hamiltonian \(h_v=-\tfrac12\Delta+v\).

The class \(\mathcal C\) includes the nuclear attraction \(-Z/r\), the repulsive barrier \(1/r^2\), and potentials that grow at infinity. An attraction \(-c/r^2\) with \(c>1/8\) violates the lower energy bound, and a delta function is not a locally integrable potential. The usual class \(L^{3/2}+L^\infty\) (Lieb 1983) is contained in \(\mathcal C\). What matters here is that \(\mathcal C\) sets no limit on the size of the potential far from the nuclei. Section~4 shows that a molecule can need this freedom.

A noninteracting ensemble has orthonormal spatial orbitals \(\varphi_i\) with occupations \(n_i\), and its density is
\[
\rho=\sum_i n_i|\varphi_i|^2,\qquad 0\le n_i\le 2,\qquad \sum_i n_i=N.\tag{4}
\]

The upper limit of two accounts for spin. We say that \(v\) \emph{represents} \(\rho\) if a normal Fock ensemble with mean \(N\) and density \(\rho\) minimizes the noninteracting energy, given by the closed form, at that mean. Minimizing over the spin-summed one-body density matrices is equivalent, because one-body reduction preserves the energy of every ensemble and every finite-energy matrix is realized by a Fock ensemble of the same energy (Section~3.4). Adding a constant to \(v\) adds that constant times \(N\) to every energy at the mean \(N\), so a potential can be unique only up to a constant.

\subsection{1.2\enspace Relation to previous work}

The minimum energy at a real mean is the lower convex envelope of the integer energies (Perdew, Parr, Levy, and Balduz 1982; Di Marino, Lewin, and Nenna 2024). If the integer energies are convex, the envelope interpolates between adjacent integers. Di Marino, Lewin, and Nenna (2024) showed that convexity can fail for nuclei of fractional charge, and whether it holds for all molecules with integer nuclear charges remains open. Theorem~1 does not depend on the answer: a line of negative slope still selects strictly bound states when the ensemble skips one or more integer counts. Csirik (2026) establishes finite-support results for a different grand-canonical problem, at fixed density.

At integer electron numbers, the ground density of every strictly bound molecule is positive and has a local scalar Kohn--Sham potential (Amin 2027a). Oldenburg (2026) gives an inverse for positive molecular densities, and Carvalho Corso (2026) proves uniqueness in a different class. At a fractional mean, a potential for each charge state is not enough, because the noninteracting electrons must reproduce the whole mixture in one potential. We therefore first find which charge states can contribute to a ground ensemble. They supply the positivity and the regularity on which the inverse rests, and we then construct one potential for their weighted total density.

It is also known that the usual class can be too small, and why. When the leading amplitude for removing an electron vanishes along a surface that extends to infinity, the Kohn--Sham potential can behave irregularly (Gori-Giorgi, Gál, and Baerends 2016). OpenAI (2026) used this mechanism to construct a three-electron Coulomb molecule with two equal nuclei whose density has no representative in the Lieb class. Haycraft (2026) found a Friedrichs Hamiltonian for that density and proved that its potential satisfies an absolute infinitesimal form bound, conditional on a further estimate. The stretched hydrogen trimer goes further in three respects: (i) its nuclei are unit protons, at any sufficiently large separation; (ii) an admixture of the two-electron ground singlet leaves the obstruction intact, throughout an open interval of fractional means; and (iii) every potential with an absolute infinitesimal form bound is excluded, including the global Kato class.

\subsection{1.3\enspace Guide to the proof}

Section~2 finds the line that supports the integer energies and shows what happens when an additional electron can escape. Section~3 constructs the potential from the density of a ground ensemble and proves that it is unique. Hydrogen illustrates the construction: when the mean passes one, a different charge state takes over the tail of the density, and the potential jumps. Section~4 uses the stretched hydrogen trimer to show why the usual potential classes are too narrow. The main text explains each step and its key equation, and Appendices~A to D give the full proofs. Section~5 relates the theorems to their formal proof in Lean.

\section{2\enspace A ground ensemble exists up to the last bound electron}

Let \(N_{\max}\) be the largest strictly bound integer count. It is finite, because \(N_{\max}<2Z+M\) (Lieb 1984), and it is at least \(Z\), because every count below \(Z+1\) is strictly bound (Zhislin 1960). We do not assume the ionization conjecture.

\medskip\noindent \textbf{Theorem 1 (attainment).} Let \(N>0\) be real. If \(N\le N_{\max}\), the least energy at mean \(N\) is attained and is the lower convex envelope of the integer energies at \(N\). Every minimizing ensemble occupies finitely many counts; each occupied nonzero count is strictly bound and its component belongs to the corresponding ground space.

If \(N>N_{\max}\), the infimum and the lower convex envelope are both \(E_{N_{\max}}\). The infimum is attained if and only if the molecule has a normalized ground state with some integer count \(n\ge\lceil N\rceil\). Every minimizer has positive weight at such a count with \(E_n=E_{n-1}\).

In other words, the molecule holds its electrons up to \(N_{\max}\). Beyond it an additional electron no longer lowers the energy, and a ground ensemble exists precisely when the molecule can hold enough electrons at exactly zero cost.

\subsection{2.1\enspace A negative supporting slope selects strictly bound states}

An additional electron can always be sent to infinity, where it costs arbitrarily little kinetic energy and interacts arbitrarily weakly with the other charges. Hence \(E_n\le E_{n-1}\). The inequality is strict when \(1\le n<Z+1\). An electron on a distant shell of radius \(R\) is attracted by the remaining positive charge \(Z-n+1\), and this attraction scales as \(R^{-1}\), which outweighs the kinetic energy of order \(R^{-2}\) at large radius. At each strict drop a ground state exists, is exponentially localized, and belongs to a finite-dimensional ground space.

The energies also grow more slowly than the number of electrons: \(E_n/n\to0\). In a hydrogenic spectrum every filled shell contributes the same energy, so the energy of the first \(K\) shells grows in magnitude as \(K\), whereas the number of their spin orbitals grows as \(K^3\). Dropping the repulsion and filling such shells gives \(E_n\ge-C(n^{1/3}+1)\) (Appendix~A.1). An infinite sequence of integer energies therefore cannot lie on a line of negative slope. With this estimate the construction does not need Lieb's bound.

The supporting line follows from these two facts. Geometrically, the construction raises a line of negative slope from below until it rests on the integer energies on both sides of the mean. Let \(0<N\le N_{\max}\). Some count at or above \(N\) is strictly bound, and its energy is lower than that of every count below \(N\). For each integer count \(q\ge N\), consider the secants that reach \(q\) from the counts below \(N\). The secant with the largest slope lies below all the points at counts below \(N\). Now let \(q\) vary, and let \(\lambda\) be the smallest of these largest slopes. It is negative, because the strictly bound count gives a negative slope, and it is attained, because the slopes tend to zero as \(q\to\infty\). The corresponding line \(L(n)\) passes through two integer energies, one at a count below the mean and one at a count at or above it, and lies below all the others. Convexity of the integer energies plays no part (Appendix~A.2).

We call the counts at which the line touches the energies its \emph{contacts}. At a contact \(n>0\) the preceding energy is at least as large as the line there. With \(d_n=E_n-L(n)\ge0\) this gives
\[
E_{n-1}-E_n=-\lambda+d_{n-1}>0.\tag{5}
\]

Thus every contact except the vacuum is a strictly bound count. The same line gives the energy of any ensemble with mean \(N\), because the average of an affine function is its value at the average count:
\[
\mathcal E(\Gamma)=L(N)+\sum_{p_n>0}p_n\left[d_n+\operatorname{Tr}((H_n-E_n)\Gamma_n)\right].\tag{6}
\]

No term of the sum is negative. Every term is zero when the ground states at the two contacts (or the vacuum at zero) are mixed in the proportions that give the mean \(N\), so the minimum is \(L(N)\) and it is attained. Conversely, in a minimizer every occupied count is a contact, and its component is a ground state. The contacts are finite in number, because \(d_n/n\to-\lambda>0\). This proves the first part of Theorem~1, including the description of every ground ensemble.

\subsection{2.2\enspace Beyond the binding limit, additional electrons may escape}

After the last strict drop all integer energies equal the same floor. This floor is the infimum at every larger mean, because one can approach it by mixing the ground state at \(N_{\max}\) with approximate ground states at an integer count \(n\ge N\). Whether the infimum is attained is a different question. An electron that escapes at zero energy gives a minimizing sequence but no normalized ground state.

If an ensemble attains the floor, so does every count that it occupies, and its mean requires positive weight at a count at or above \(\lceil N\rceil\). Conversely, if a threshold ground state with such a count exists, we mix it with the ground state at \(N_{\max}\) to attain the floor at the desired mean. This proves the second part of Theorem~1 (Appendix~A.2). Section~3 shows that even when such a threshold ground ensemble exists, its density has a local Kohn--Sham potential.

Hydrogen shows both regimes (Figure~1(a)). For a fixed proton the integer energies are \(E_0=0\), \(E_1=-1/2\), and \(E_2\simeq-0.527751016544\) hartree (Petrimoulx et al.~2025). Because \(N_{\max}<3\) by Lieb's bound and H\(^-\) is bound, the energy floor begins at \(N=2\). The slopes of the two downward segments are the negatives of the ionization energy and the electron affinity. When the integer energies are not convex, a segment can skip an integer (Figure~1(b)).

\begin{figure}[tbp]\centering\includegraphics[width=1.0\textwidth]{figures/fig1-energy.png}\par\medskip\begin{minipage}{0.97\textwidth}\small

\textbf{Figure 1: Energy at a fractional mean electron number.} (a) Hydrogen: the integer energies and the straight segments that give the minimum energy at intermediate means. The inset magnifies the scale of the electron affinity, where the drop from one to two electrons is distinct from the flat plateau (dashed), which gives the energy infimum beyond two electrons. (b) Schematic nonconvex integer energies. A third electron is not bound, so three electrons have the same energy as two, and their point lies above the supporting line between two and four. At a mean of three the ground ensemble is an equal mixture of counts two and four. Di Marino, Lewin, and Nenna (2024) proved that six fractionally charged nuclei behave in this way: they bind two or four electrons, but not three. The values in (b) illustrate this mechanism and are not molecular calculations.

\end{minipage}\end{figure}

\section{3\enspace Every attained ground density has a Kohn--Sham potential}

\medskip\noindent \textbf{Theorem 2 (representation).} Let \(N>0\), and let \(\rho\) be the spin-summed density of a minimizing interacting ensemble at mean \(N\).

(a) The density has a continuous representative, positive everywhere and locally in \(W^{2,2}\). A real scalar potential \(v\in L^2_{\rm loc}\) in the class \(\mathcal C\) reproduces \(\rho\) by a noninteracting ground ensemble at mean \(N\). Among potentials in \(\mathcal C\) it is unique up to an additive constant almost everywhere.

(b) The sum \(v+V\) is locally essentially bounded, and \(v\) is smooth away from the nuclei.

Both parts are conditional on attainment, not on strict binding. In particular they require no exponential decay at the ionization threshold.

\medskip\noindent \textbf{Corollary (occupations).} The independent ground ensemble can be chosen as a mixture of Slater determinants with \(\lfloor N\rfloor\) or \(\lceil N\rceil\) electrons. Its occupied orbitals are eigenfunctions of \(h_v\); partially occupied orbitals share the highest occupied level. It reproduces the density and mean, has finite kinetic energy, and minimizes the independent energy over normal Fock ensembles at that mean.

The interacting ensemble may mix several charge states, and the determinants need not have the same electron counts. The theorem asks only that the two ensembles have the same density, and hence the same mean.

\subsection{3.1\enspace Even a ground state at threshold has positive density}

The density of a normal Fock ensemble is obtained by summing the one-electron marginals of its number components; the sum is integrable because its integral is the finite mean electron number. There are only finitely many electron counts at which a ground state is attained for these fixed nuclei (Appendix~B.7). At every occupied count the conditional state is supported on the ground eigenspace. The density is continuous and locally in \(W^{2,2}\), even if a ground eigenspace at threshold is not known to have finite dimension.

Suppose a ground vector has a density zero at a point, and take the least positive count for which this occurs. If the vector has no exponential decay, slowly growing exponential weights with vanishingly small gradients produce a normalized minimizing sequence that retains the zero but loses mass at infinity. Localizing the sequence according to how many electrons stay near the nuclei and selecting normalized slices in the coordinates of the retained electrons gives an actual ground vector of smaller count, at the same energy and with the same zero. The count is positive, because the molecular ground energy is negative. This contradicts the choice of the least count. The least counterexample must decay exponentially. The localized zero-exclusion argument of the companion paper then rules it out, with a gap-free translation argument in the remaining case of a molecule consisting of just one nucleus at the zero (Appendix~B.7).

The same local density estimates that give the signed Coulomb curvature bound in the companion paper apply to these ground sectors: they use the common eigenvalue equation, not the ionization gap. They yield the same local input for the relative-density inverse and the nuclear-pole estimate, regardless of whether the ensemble is strictly bound (Appendix~B.7).

In the binding regime, Theorem~1 places every nonvacuum component of the ensemble in a finite-dimensional ground space at a strictly bound count. The density is a finite weighted sum of these integer densities and inherits their stronger global estimates (Amin 2027a):
\[
\int\rho=N,\qquad \sqrt\rho\in H^1,\qquad \Delta\rho\in L^1,\qquad
\Delta\rho+4V\rho\in L^\infty.\tag{7}
\]

The gradient estimate follows by taking the norm of the vector of weighted square roots, and the other bounds add linearly. The density is Lipschitz, smooth away from the nuclei, and exponentially decaying. These bounds in particular imply \(\rho\in W^{2,2}_{\rm loc}\). For the behavior of the potential at the nuclei only the local version of these curvature and regularity estimates is needed.

\subsection{3.2\enspace Relative density variations give the orbital equations}

The charge states together have one density, and we look for one potential that belongs to it. Let \(T_s(\sigma)\) be the least kinetic energy of noninteracting states with density \(\sigma\), whose number of electrons \(\int\sigma\) may vary with the density. A one-body density matrix with occupations of at most two attains this minimum. The inverse construction depends only on the density: it applies to any continuous, positive density of finite mass with \(\sqrt\rho\in H^1\), \(\Delta\rho\in L^1_{\rm loc}\), and \(\Delta\rho\le C_K\rho\) on every compact set \(K\) (Appendix~B.2--B.4).

We vary the density in proportion to itself, from \(\rho\) to \((1+u)\rho\). A small bounded \(u\) then keeps the density positive, even far from the molecule, where the density tends to zero. For bounded relative changes with \(\sqrt\rho\,\nabla u\in L^2\) and \(u\in H^1_{\rm loc}\), the function \(T_s((1+u)\rho)\) is convex. It is also bounded above for small \(u\), because electrons with a nearby density can be placed in thin slabs at a finite cost in kinetic energy (Appendix~B.2). A convex function with such a bound is continuous and has a continuous real subgradient \(\ell\) at zero. For every competing matrix \(\gamma\) with an admissible relative density change,
\[
T(\gamma)-T_s(\rho)\ge\ell(\rho_\gamma/\rho-1).\tag{8}
\]

The orbital equations follow from (8). We vary the occupation numbers to fix the sign of each occupied level, and rotate occupied orbitals into unoccupied ones to obtain their equations and a lower bound on the energy of every other orbital. Because the trace is not fixed, a partially occupied level can gain or lose occupation, and its first variation must vanish. The energy origin of these equations is thus the Fermi level. In particular,
\[
q(a,\varphi_i)=\varepsilon_i\langle a,\varphi_i\rangle,\quad
\varepsilon_i\le0,\qquad \varepsilon_i=0\quad(0<n_i<2),\tag{9}
\]
where \(q(a,b)=\tfrac12\int\nabla a\cdot\nabla b-\ell(ab/\rho)\) for orbitals \(a\) and \(b\) that are bounded relative changes times \(\sqrt\rho\). All negative levels are fully occupied.

It remains to show that the functional \(\ell\) is given by an ordinary function. The orbitals at the Fermi level may be infinite in number, so their equations cannot simply be added one by one. We vary all partially occupied orbitals together and lower the full occupations by an amount of order \(t^2\), so that the varied matrix stays below the occupation limit of two. This correction does not affect the first variation. We then differentiate in both directions and add the equations of the full orbitals. The result is the same decomposition as at integer electron number:
\[
v=\frac{\Delta\rho/4-\tau+e}{\rho},\quad
\tau=\tfrac12\sum_i n_i|\nabla\varphi_i|^2,\quad
e=\sum_i n_i\varepsilon_i|\varphi_i|^2.\tag{10}
\]

The potential consists of the curvature of the density, the kinetic energy of the orbitals, and their levels, each divided by the density.

\subsection{3.3\enspace The orbitals are a ground ensemble in this potential}

Orbital equations on compact test functions do not yet identify a ground ensemble. The full energy form must also have a lower bound and a closure. The lowest occupied orbital \(g\) supplies both. It can be chosen positive and bounded away from zero on every ball, and its equation yields the ground-state identity
\[
q_v(f)-\varepsilon_*\|f\|_2^2=\tfrac12\int g^2|\nabla(f/g)|^2,\tag{11}
\]
where \(\varepsilon_*\) is its level. Thus the energy of \(f\) above the lowest level is the kinetic energy of the ratio \(f/g\) with the weight \(g^2\). It is never negative, which gives the lower bound, and a sequence \(f_k\to0\) that is Cauchy in this energy has energy tending to zero, which gives closability.

Cutoffs at larger and larger distances place every occupied orbital in the domain of the closed form, where it is an eigenfunction of \(h_v\). The energy is nonnegative on the orthogonal complement of the filled orbitals with negative levels. An orbital can therefore have an energy below the Fermi level only through its overlap with these filled orbitals. Filling the negative levels and distributing the remaining trace among the orbitals at zero then minimizes the energy, and \(v\) represents \(\rho\).

The poles of the nuclei are already in the density. By the local curvature bound in (7) and its threshold analogue in Appendix~B.7, together with positivity, \(\Delta\rho/(4\rho)\) equals \(-V\) plus a locally bounded function. The ratio \(e/\rho\) is an average of the occupied levels and is bounded. The occupied orbitals have bounded gradients on every ball relative to \(\sqrt\rho\), by an elliptic estimate that uses the positivity of \(g\). Hence \(v+V\in L^\infty_{\rm loc}\) by (10), and the same argument, applied repeatedly away from the nuclei, makes \(v\) smooth there (Appendix~B.6).

In the usual decomposition of the Kohn--Sham potential, the exact exchange--correlation potential is \(v_{\rm xc}=v+V-v_{\rm H}\), where \(v_{\rm H}(x)=\int\rho(y)/|x-y|\,dy\). The density belongs to \(L^1\cap L^3\), since \(\sqrt\rho\in H^1\). Splitting the Coulomb kernel into its parts inside and outside the unit ball gives a bounded, continuous Hartree potential \(v_{\rm H}\). Away from the nuclei it is smooth, as the density is, because \(-\Delta v_{\rm H}=4\pi\rho\). The attraction of the bare nuclei thus accounts for the entire \(1/r\) pole of the Kohn--Sham potential, and \(v_{\rm xc}\) stays locally bounded. The difficulty with the usual potential classes lies far from the nuclei, as the trimer in Section~4 shows.

\subsection{3.4\enspace Two electron counts suffice for the independent ensemble}

The minimizing matrix must still be realized by a normal Fock ensemble at the same mean. In one direction, the Pauli principle reduces every such ensemble to a positive spin-summed matrix with occupations of at most two and trace \(N\), and the energies agree, even when they are infinite (Appendix~B.5). In the other direction, we round the occupations.

Each spatial occupation \(n_i\) of a minimizing matrix gives two spin-orbital weights \(n_i/2\le1\). We lay half-open intervals of these lengths end to end along \([0,N)\) and place over them a row of points with unit spacing, shifted by a random offset that is uniformly distributed in \([0,1)\). An orbital is selected if its interval contains one of the points. No interval is longer than one, so an orbital is selected at most once, and the probability of selecting it is the length of its interval. The number of selected orbitals is the number of points in \([0,N)\), which is always \(\lfloor N\rfloor\) or \(\lceil N\rceil\). At a mean of 2.3, for example, seven determinants in ten have two electrons and three have three. The resulting mixture has the original occupations as its one-body marginals, and hence has the prescribed density and, when the shifted energy is finite, the same energy.

For the representing matrix, all negative levels are filled and the other electrons occupy only orbitals at zero. Every determinant is therefore stationary and minimizes at its own count, and their mixture minimizes at the prescribed mean (Appendix~B.3). The argument requires neither a gap at the partially occupied level nor a finite number of orbitals there.

Figure~1(b) shows how different the two ensembles can be. In the example of Di Marino, Lewin, and Nenna (2024, Section~5), an ensemble of two- and four-electron states achieves the minimum at mean three. The corollary gives an independent ensemble with the same density that consists entirely of three-electron determinants, although the nuclei of Di Marino, Lewin, and Nenna cannot bind three electrons.

\subsection{3.5\enspace The common occupied orbitals determine the potential}

To prove uniqueness, we show that two representing Hamiltonians share a finite-dimensional space of occupied orbitals. On this space their difference takes only finitely many values, and its local regularity prevents it from jumping between them.

Let \(w\in\mathcal C\) be another potential with a ground ensemble of density \(\rho\), and let \(\gamma'\) be its one-body matrix. Its energy is finite by definition, but its kinetic energy could a priori be infinite. Its occupied orbitals are locally bounded by the density. We clip smooth approximants in the form norm to obtain local Sobolev regularity, and the orbital equations with a cutoff then give the estimate
\[
T(\gamma')\le\tfrac12\|\nabla\sqrt\rho\|_2^2+\operatorname{Tr}(h_w\gamma')-cN<\infty,\qquad c=\inf\sigma(h_w).\tag{12}
\]

The kinetic energy of every competing ground ensemble is therefore finite, and we can compare matrices of equal density. The familiar comparison uses the integral \(\int w\rho\) (Hohenberg and Kohn 1964), which may not exist for a potential in \(\mathcal C\), because the class asks nothing of its size far from the nuclei. We compare the two matrices after a cutoff at a large distance, where their potential energies are equal, and then remove the cutoff. The competing matrix thus also minimizes \(T_s(\rho)\) and represents \(\rho\) for \(v\).

The two potentials now share occupied orbitals, and this fixes their difference. The eigenspace of \(\gamma'\) that contains the lowest orbital \(g\) is invariant under both Hamiltonians, and because its occupation is positive, it has finite dimension. On this space \(w-v\) acts as a symmetric matrix. Diagonalizing this matrix shows that \(w-v\) takes only finitely many values almost everywhere. Since \(w-v=((h_w-h_v)g)/g\) and \(g\) is positive, \(w-v\) belongs locally to \(H^1\). A function in \(H^1_{\rm loc}\) with finitely many values has zero gradient, and since \(\mathbb R^3\) is connected, \(w-v\) is a single constant.

\subsection{3.6\enspace Crossing one electron changes the tail of hydrogen}

For hydrogen the inverse can be written down. At \(0<N\le1\) the ground density is \(N\rho_{\rm H}\) with \(\rho_{\rm H}=\pi^{-1}e^{-2r}\), and at \(1<N\le2\) it is \((2-N)\rho_{\rm H}+(N-1)\rho_{\rm H^-}\). At every attained mean \(0<N\le2\), one spatial orbital suffices to represent the density, because the lowest spatial level is simple and can hold two electrons (Appendix~B.2 and B.4). The orbital has occupation \(N\), modulus \(\sqrt{\rho/N}\) and eigenvalue \(\varepsilon\). For hydrogen this gives the potential:
\[
v-\varepsilon=\frac{\Delta\sqrt\rho}{2\sqrt\rho}.\tag{13}
\]

The electron affinity sets the tail of the anion. The asymptotic amplitude of the outer electron of H\(^-\) is proportional to \(e^{-\kappa r}/r\), with \(\kappa=\sqrt{2A_{\rm H}}\) and \(A_{\rm H}=E_1-E_2\) (Barklem 2021). It decays more slowly than the amplitude \(e^{-r}\) of the atom, so the anion supplies the tail of the density at every \(N>1\), however small its weight. With the potential chosen to vanish at infinity, the orbital energy is \(-1/2\) at or below one electron and \(-A_{\rm H}\) above one.

Now let \(N\) decrease to one. At each fixed radius away from the nucleus, the density and its derivatives approach those of H, but the tail keeps the slower rate of the anion. The potential therefore approaches \(-1/r+(1/2-A_{\rm H})\) at each fixed radius, while it still vanishes at infinity. This is the discontinuity for hydrogen proved by Sagvolden and Perdew (2008). As the weight of H\(^-\) decreases, the crossover of the density and the step of the potential move outward together (Figure~2). No choice of additive constants restores uniform convergence to the hydrogen potential: convergence at infinity forces the constants to tend to zero, while the interior retains the jump.

\begin{figure}[tbp]\centering\includegraphics[width=1.0\textwidth]{figures/fig2-hydrogen.png}\par\medskip\begin{minipage}{0.97\textwidth}\small

\textbf{Figure 2: Density and Kohn--Sham potential of hydrogen at fractional electron number.} (a) Spherical electron densities around a fixed proton at \(N=2\) (H\(^-\)), \(1.01\), \(1.0001\), and \(0.9\). The density at \(N=0.9\) is that of the neutral atom, scaled. The small contribution of H\(^-\) eventually determines the tail of every mixture with \(N>1\). (b) The potential relative to hydrogen, \(v(r)+1/r\), with the same zero at infinity. As \(N\) decreases to one, the inner shift approaches \(I_{\rm H}-A_{\rm H}=0.472249\) hartree, where \(I_{\rm H}=1/2\), and the step moves outward. At \(N=1.1\) the shift near the nucleus is slightly larger. The potential in (b) drops just beyond the radius at which the neutral and ionic contributions to the density in (a) are equal, near 6 bohr for \(N=1.01\) and near 10 bohr for \(N=1.0001\). The density of H is exact; that of H\(^-\) is computed from a 70-term explicitly correlated wavefunction.

\end{minipage}\end{figure}

The H\(^-\) wavefunction in Figure~2 is a symmetric Hylleraas-type expansion with a diffuse exponential scale fixed by the electron affinity. Its variational energy is \(-0.527750340\) hartree, compared with \(-0.527751016544\) from Petrimoulx et al.~(2025). The numerical density illustrates the inverse formula and carries no certified error bound.

\section{4\enspace Three distant hydrogen atoms require a larger potential class}

We now place three protons far apart on an equilateral triangle, with a mean electron number just below three, so that each proton holds nearly one hydrogen atom. In this stretched trimer the electrons are almost independent, and nothing unusual happens near the nuclei. The obstruction appears far outside the molecule.

The usual classes of potentials have one property in common. A potential is \emph{absolutely infinitesimally form-bounded} if for every \(\epsilon>0\) there is a finite \(C_\epsilon\) with
\[
\int |v||f|^2\le\epsilon\int|\nabla f|^2+C_\epsilon\int|f|^2,\qquad f\in H^1.\tag{14}
\]

This bound says that an arbitrarily small share of the kinetic energy controls the potential energy, even when the potential is replaced by its absolute value. The Lieb class \(L^{3/2}+L^\infty\) and the global Kato class \(K_3\) both satisfy (14) (Appendix~D.2). Membership in \(\mathcal C\) does not require this bound.

\medskip\noindent \textbf{Theorem 3 (uniform trimer obstruction).} There are \(D_0\) and \(0<t_0<1\) such that for every equilateral arrangement of three unit-charge nuclei with separation \(D>D_0\), one can select a three-electron ground state and a two-electron ground state whose mixture, with weights \(1-t,t\), is a minimizing ensemble at mean \(3-t\) for every \(0<t<t_0\). No absolutely infinitesimally form-bounded potential represents its density by a minimizing one-body state or a normal Fock ground ensemble. In particular the global Kato and Lieb classes do not suffice. Theorem~2 supplies a representing potential in \(\mathcal C\).

The selected neutral state is real, even under the mirror that interchanges two of the nuclei, and has \(M_S=1/2\). The two-electron state is a ground singlet. For each geometry the same pair works throughout the interval of mixture weights.

The statement on Fock ensembles follows from the one on one-body states and Theorem~2. If an absolutely infinitesimally form-bounded potential represented the density by a Fock ground ensemble, it would belong to \(\mathcal C\), and by uniqueness it would equal the potential of Theorem~2 up to a constant. The bound (14) is unchanged by a constant, so the potential of Theorem~2 would satisfy it too, which the first statement excludes (Appendix~D.2).

Theorems~2 and 3 together show where the potential leaves the usual classes: it is essentially unbounded outside every ball that contains the nuclei in its interior. If it were essentially bounded outside one such ball, then, because \(v+V\) is locally bounded, \(v+V\) would be bounded everywhere. The potential \(v\) would belong to \(L^{3/2}+L^\infty\), contrary to Theorem~3.

The physical reason is a cancellation far from the molecule, by the mechanism of Gori-Giorgi, Gál, and Baerends (2016). Consider the amplitude for one electron of the neutral trimer to be far away while the other two are in the ground state of the ion. It is a sum of three waves, one from each atom, with the relative weights \(1,-\tfrac12,-\tfrac12\). The waves cancel along a surface outside the molecule. The full density does not vanish there, but it has a narrow dip. Because no orbital can hold more than two electrons, the least kinetic energy for this density requires an orbital that is odd under the mirror. This orbital must follow the dip, and a potential that lets it vary so rapidly cannot satisfy (14).

\subsection{4.1\enspace A common supporting line selects both charge states}

Let \(D\) be the side of the triangle, and fix a mirror plane that interchanges two of the protons. We first show that the neutral and the singly ionized ground states do take part in the ground ensemble. For large \(D\) the two- and three-electron energies are \(-j/2-3/D+O(D^{-4})\) with \(j=2,3\), whereas \(E_1=-1/2-2/D+o(D^{-1})\) (Appendix~C). These numbers are the energies of \(j\) separate hydrogen atoms and the classical interactions between their charges. With four or more electrons, some electron shares an atom with another or stays outside, and the energy exceeds \(-j/2\) by an amount that grows in proportion to \(j\).

The line through counts two and three therefore lies strictly below all the other integer energies. The chosen ground states yield the minimum throughout the interval between them, and no assumption of convexity is needed.

\subsection{4.2\enspace Cancellation creates a narrow positive minimum}

For \(j\) electrons let \(F_j(x)=\sqrt j\,\Psi_j(x,\cdot)\). This is the amplitude for finding one electron at \(x\), and we call it the \emph{removal amplitude}; it is a vector in the space of the spin of that electron and the positions and spins of the others. Its squared norm is the density \(\rho_j(x)\). If \(I_j=E_{j-1}-E_j\), then \(I_2>I_3\) (Appendix~C.5), so the removal amplitude of the ion decays faster than that of the neutral trimer. The neutral amplitude sets the scale \(w(r)=e^{-\kappa r}r^p\), with \(\kappa=\sqrt{2I_3}\) and \(p=1/\kappa-1\).

Consider a direction nearly perpendicular to the plane of the nuclei, and project the neutral removal amplitude onto the ground state of the ion. In one mirror half-space the projection crosses zero along such directions, at an angle of order \(D^{-1}\) from the axis through the center of the triangle (Figure~3(a)). Divided by \(w\), it is a function \(B\) whose derivative across the zero, with respect to the angle, is bounded away from zero. The full density amplitude on the same scale is
\[
\frac{\sqrt{\rho_t}}{w}=
\left\|\frac{1}{w}(\sqrt{1-t}F_3,\sqrt t F_2)\right\|=\mathcal A,\qquad
\rho_t=(1-t)\rho_3+t\rho_2.\tag{15}
\]

The contribution of the ion is exponentially small on this scale. Where \(B\) vanishes, the density stays positive, because the electrons that remain can also be in excited states of the ion, and because the ion contributes its own density. These contributions are small, however: \(\mathcal A^2=(1-t)B^2+O_D(r^{-4})\). The density therefore has a narrow positive minimum, as Figure~3(b) shows.

\subsection{4.3\enspace The occupation limit forces an odd orbital through the minimum}

Suppose for contradiction that a potential obeying (14) represents this density. Because the lowest energies fill first and the trace \(3-t\) exceeds two, the simple positive bottom orbital must be doubly occupied. We reflect the minimizing matrix across the mirror plane and compare the equations of the bottom orbital; this makes the potential even. The occupied orbitals can then be chosen real and either even or odd.

We separate the size of the occupied orbitals from their direction. At each point the numbers \(\sqrt{n_i}\,\varphi_i(x)\) are the components of a vector, which has the form \(\Phi=AU\) with \(A=\sqrt{\rho_t}\) and \(\|U(x)\|=1\). The density fixes \(A\), and only the direction \(U\) is free. The kinetic energy above the von Weizsäcker term and the occupation limit become
\[
2\left(T_s-\tfrac12\|\nabla A\|_2^2\right)=
\int\rho_t|\nabla U|^2,\qquad \int\rho_t U\otimes U\le2.\tag{16}
\]

The excess kinetic energy is the cost of turning the vector \(U\) from one place to another, and no direction can hold more than two electrons.

Near each atom \(U\) points mainly in one direction, and the turning takes place on the bridges between the atoms. If all orbitals are even under the mirror, the two mirror-related atoms have the same direction. Together they fill it with nearly two electrons, and the direction at the third atom must be nearly orthogonal to it. This requires two turns by a right angle, on two of the three bridges. If odd orbitals are allowed, the three directions can be spread evenly. With equal overlaps \(c\) between them, the largest occupation is \(1+2c\), so the limit of two permits every angle down to 60°. Three turns by about 60° cost less than two right angles: in the units of Appendix~C.4, at most 4.66 against at least \(16/\pi\approx5.09\). This comparison is uniform for sufficiently large separations and sufficiently small positive weights \(t\), so an odd orbital must be occupied.

The bottom orbital is even and doubly occupied, which leaves a trace of \(1-t<2\). No other level can therefore be full, and every other occupied orbital, the odd one included, lies at the Fermi level. We shift this level to zero and take the odd orbital \(h\) positive in its mirror half-space. Its positive occupation bounds it above by \(CA\). Its equation and the identity for the density give \(\rho_t^{-1}\operatorname{div}(\rho_t\nabla(h/A))\le0\). To bound \(h/A\) from below, Appendix~D.1 constructs a nonnegative function with the opposite inequality directly from both removal amplitudes, so that the projection, which vanishes on the surface, never appears in a denominator. The comparison yields
\[
cA\le h\le CA\tag{17}
\]
throughout a smaller patch around the surface, far from the molecule. The odd orbital therefore follows the density amplitude through its minimum.

\subsection{4.4\enspace The narrowing minimum defeats the global form bound}

The minimum becomes narrower with distance. At the zero of \(B\) the amplitude \(A\) is at most \(Cw/r^2\), and at an angle of order \(r^{-2}\) from it, \(A\) has risen to any fixed larger multiple of \(w/r^2\). By (17) the odd orbital \(h\) changes by at least a factor of two across this distance, which is of order \(1/r\) (Figure~3(c)). The Cauchy--Schwarz inequality bounds the integral of its squared logarithmic gradient along such an arc from below by a multiple of \(r\). Integrated over a range of latitudes and an annulus \(R<r<2R\), the cost is at least \(cR^3\).

We compare this cost with the energy available on a thin strip around the surface. For fixed small \(\eta\), a cutoff \(\chi\) that covers these arcs has a support of volume at most \(C\eta R^3\) and a gradient cost of at most \(C(R+\eta^{-2}R^2)\). We test the zero-energy equation of the orbital with \(\chi^2/h\), which gives
\[
cR^3\le\int \chi^2|\nabla\log h|^2
\le 4\int v_+\chi^2+4\int|\nabla\chi|^2.\tag{18}
\]

By the form bound (14) with \(f=\chi\), the right side is at most \(C_v\eta R^3+O_\eta(R^2)\). We let \(R\to\infty\) and then shrink \(\eta\), which contradicts \(c>0\). This proves that no absolutely infinitesimally form-bounded potential represents the density.

The contradiction does not come from a singularity at any point. It comes from the integrated cost of many narrow crossings, each in a region of exponentially small density, which together exceed what the bound (14) allows.

\begin{figure}[tbp]\centering\includegraphics[width=1.0\textwidth]{figures/fig3-trimer.png}\par\medskip\begin{minipage}{0.97\textwidth}\small

\textbf{Figure 3: The far-field mechanism of the trimer obstruction (schematic).} (a) Three protons, the center of their triangle (cross), the mirror plane that interchanges two of them (shaded), and an exterior patch around the surface on which the leading removal amplitude crosses zero. The patch lies far above the plane of the nuclei, near the perpendicular axis, in one mirror half-space. The radial distance is compressed and the angle from the axis exaggerated. (b) The amplitude \(B\) for removing an electron and leaving the ion in its ground state crosses zero. The normalized density amplitude \(\sqrt{\rho_t}/w\) stays positive, with a narrow minimum (shaded). (c) In a smaller patch the occupied odd orbital \(h\) is comparable to the density amplitude, so it at least doubles over a physical arc of order \(r^{-1}\). Over the annulus, the integrated squared logarithmic gradient is then at least of order \(R^3\), more than the absolute infinitesimal form bound allows.

\end{minipage}\end{figure}

\section{5\enspace The proof is checked in Lean}

The three theorems, the occupation corollary, and the supplementary results listed in the source repository are proved in Lean (de Moura and Ullrich 2021), starting with the fixed nuclei and Coulomb Hamiltonian (1). The proofs use only the three standard axioms of its mathematical library, Mathlib (The mathlib Community 2020): propositional extensionality, choice, and the soundness of quotients. The source is in the repository \href{https://github.com/exact-orbitals/ks-molecules}{exact-orbitals/ks-molecules} and the version 2.2 archive (Amin 2027b).

The mathematical statements follow the argument of the paper. They identify the last strictly bound count and the energy envelope; at every attained positive mean they give the positive density, the potential and its occupied orbitals, the stationary determinant ensemble, and the uniqueness and regularity of the inverse. They also state the three excluded potential classes and exterior unboundedness for the physical trimer mixtures. Table~1 locates the main theorems in the namespace \texttt{MolecularGround.Fractional}. The supplementary declarations cover the energy envelope, attained fixed-count ground states, the density estimates, the equivalence with one-body minimization, the orbital formula, the Hartree and exchange--correlation potentials, and the single-orbital inverse at every attained mean up to two. The general density inverse of Section~3.2 is given by \texttt{PositiveRegularDensity.exists\_unique\_potential}.

\needspace{12\baselineskip}\medskip\noindent \emph{Table 1: Main theorems and their Lean declarations.}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Name in Lean
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Theorem~1, the division at the last strictly bound count & \texttt{physical\_real\_mean\_threshold} \\
Theorem~2 and the occupation corollary, at every attained positive mean & \texttt{physicalRealMeanRepresentation} \\
Theorem~3, the ground ensemble, one-body and Fock exclusions, and exterior unboundedness & \texttt{sharpUniformTrimerFullClass} \\
\end{longtable}

The local Sobolev regularity and locally square-integrable potential of Theorem~2 are given explicitly in \texttt{fractional\_\allowbreak{}ground\_\allowbreak{}density\_\allowbreak{}attained\_\allowbreak{}local\_\allowbreak{}regularity}. The shared definitions and all 46 statements for the two papers are in \texttt{Challenge.lean}. The corresponding proofs are in \texttt{Solution.lean} and its imported modules. The repository's scope guide relates the declarations to each paper. The kinetic-energy estimate (12) uses a finite-kinetic matrix; the separate inverse and uniqueness theorem establishes that finiteness for competing ground ensembles. The local Sobolev condition is expressed by requiring each smooth compactly supported cutoff of the density to lie in \(H^1\) with a weak Laplacian in \(L^2\), which is equivalent to local \(W^{2,2}\). The two directions of the reduction to one-body matrices are checked as stated in Section~3.4. For the hydrogen example, the checked admixture theorem is conditional on the density and tail hypotheses; their application to hydrogen uses the cited spectral and asymptotic results.

\subsection{Use of AI}

The written proof and its Lean formalization were generated entirely by AI models. The main models were Astra 6.3 (OpenAI) and Claude Opus 5.6 (Anthropic). Astra found the argument for attainment without convexity, the inverse at a fractional mean, and the obstruction in the stretched trimer. Opus proposed shorter proofs and reviewed the mathematics. Both contributed to the Lean formalization. AI models also drafted almost all of the prose, produced the figures, and searched the literature to assess novelty and attribution.

Lean verifies every logical step of the formal proof from the stated axioms. Independent AI reviewers compared the formal statements with the written theorems. The author read the 46 Lean statements for the two papers and verified their correspondence with the mathematics presented here.

The author developed the discovery system, chose the research question and the standard of proof, directed the work, and edited and assessed the manuscript. The author takes full responsibility for its content.

\section{6\enspace Conclusions}

The charge states of a molecule and the occupations of its Kohn--Sham orbitals have different meanings. The six fractionally charged nuclei of Di Marino, Lewin, and Nenna (2024) show how far the two can differ: they bind two or four electrons, but not three. The minimum at mean three is attained by an equal mixture of two- and four-electron states (Di Marino, Lewin, and Nenna 2024, Section~5). Its density is nevertheless reproduced by determinants of three electrons, a number that these nuclei cannot bind. Even in an exact calculation, orbital occupations cannot simply be read as the distribution of molecular charge.

A continuous energy curve does not make the inverse potential continuous. The ensemble energy is convex, continuous, and piecewise linear in the electron number, even when the integer energies fail to be convex. Where a segment skips an integer, its slope is the average energy change per electron over several electrons, not the single-electron energy change at either end. Yet hydrogen shows how far the potential can jump under an arbitrarily small change in the density. A vanishing admixture of H\(^-\) changes the density by a uniformly vanishing amount, while raising the interior potential by about 0.47 hartree relative to infinity. Thus even uniform convergence of the densities does not give uniform convergence of the inverse potentials, whatever constants are added to them.

Hydrogen and the trimer point to the same fact: a region with exponentially little charge can control the exact Kohn--Sham potential of the whole molecule. In hydrogen the slow decay of a vanishing anion contribution fixes the shift throughout the interior. In the trimer a cancellation in a narrow region far from the nuclei forces the potential outside the usual global classes. For every attained ground ensemble the exact theory is milder at the nuclei: the Coulomb singularity belongs entirely to the nuclear field, and the exchange--correlation potential is locally bounded. An approximate functional whose potentials always remain in the Lieb or global Kato class cannot reproduce any of these trimer densities exactly. An integrated energy can miss this limitation, because the charge involved is exponentially small. Tests of the density tail and of the orbitals can show it.

Beyond the last strict drop the supporting slope is zero. The open question at a given mean is whether a ground ensemble is attained. Once it exists, its density determines one local potential even without strict binding, with the same uniqueness and local behavior at the nuclei. This separation of attainment and inversion may also be useful for thermal and spin-resolved ensembles, where one would first identify the minimizing states and then vary their density in proportion to itself.

The kinks in the ensemble energy come from changes in its global supporting line. Hydrogen shows that the potential jump, by contrast, is controlled by the charge state that determines the asymptotic density. A general theory of the derivative discontinuity in molecules must connect these two mechanisms, including at the binding threshold.

\section{Appendices: the full proofs}

The appendices give the proofs in full. Each begins with its main statement and an outline of its proof. The positivity and regularity of strictly bound integer ground densities are taken from the companion article (Amin 2027a); Appendix~B.7 extends positivity and the inverse to attained thresholds.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1300}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.5700}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Appendix
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Contents
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
For Section
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Page
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
A & The supporting line of the integer energies and attainment at threshold & 2 & \pageref{app-A} \\
B & The potential of a density at a real mean, its uniqueness, and its local regularity & 3 & \pageref{app-B} \\
C & The ground states of the stretched trimer and the cost of turning on its bridges & 4.1 to 4.3 & \pageref{app-C} \\
D & The narrow minimum far from the nuclei, and the usual classes of potentials & 4.3, 4.4 & \pageref{app-D} \\
\end{longtable}

\needspace{10\baselineskip}\section{Appendix A: The supporting line and attainment at threshold}\label{app-A}

\textbf{Main statement.} Theorem~1. If some integer count at or above the mean \(N\) is strictly bound, the least energy is attained, and every minimizer consists of ground states at finitely many strictly bound counts and, possibly, the vacuum. If no such count is strictly bound, the infimum is the constant \(E_{N_{\max}}\), and it is attained exactly when a ground state exists at some count at or above \(N\).

\textbf{Outline of the proof.} We first show that the integer energies decrease and that they grow more slowly than the number of electrons. These two facts give a line of negative slope that touches the energies on both sides of the mean and lies below all the others, without assuming convexity. The excess energy of an ensemble above this line is a sum of nonnegative terms, and the minimizers are the ensembles for which every term is zero. Beyond the last strictly bound count the line is horizontal, and the floor is attained only by a ground state with enough electrons.

Throughout, \(E_n\) is the infimum of the energy of \(n\) electrons, \(E_0=0\), and \(\underline E\) is the lower convex envelope of these numbers. There is at least one nucleus. A count \(n\ge1\) is strictly bound if \(E_n<E_{n-1}\). The condition \(N\le N_{\max}\) means that some integer \(q\ge N\) is strictly bound; the next integer \(\lceil N\rceil\) need not be. This holds at every mean up to the total charge \(Z\), and above it as far as the molecule binds.

\subsection{A.1\enspace The integer energies}

\medskip\noindent \textbf{Lemma A.1.} (a) \(E_n\le E_{n-1}\) for \(n\ge1\), with strict inequality if \(n<Z+1\). (b) \(E_n/n\to0\). (c) Every strictly bound count has a ground state.

\smallskip\noindent \emph{Proof.} Part (c) is Theorem~A.1 of the companion article (Amin 2027a).

(a) Let \(\Phi\) be a normalized state of \(n-1\) electrons, supported where all \(|x_i|<R\), with \(R>0\) so large that the ball of radius \(R\) contains every nucleus. We put electron \(n\) into the shell state \(g_R(x)=R^{-3/2}g(x/R)\), where \(g\) is smooth, radial, and normalized with support in \(1<|x|<2\), and antisymmetrize. The terms of the antisymmetrized state have disjoint supports. By Newton's theorem every charge inside the shell sees the same potential, and therefore
\[
 E_n\le\langle\Phi,H_{n-1}\Phi\rangle+\frac{c_1}{R^2}-(Z-n+1)\frac{c_2}R,\qquad
 c_1=\tfrac12\|\nabla g\|_2^2,\quad c_2=\int\frac{g^2}{|x|}>0. \tag{A.1}
\]
For a fixed \(\Phi\) with compact support and energy close to \(E_{n-1}\), the limit \(R\to\infty\) gives \(E_n\le E_{n-1}\).

The strict inequality follows by induction on \(n<Z+1\). A state with \(n-1\) electrons and the energy \(E_{n-1}\) exists: it is the vacuum or, by the induction hypothesis and (c), a ground state \(\Psi\). Take \(\Phi=\chi\Psi/\|\chi\Psi\|\) with a symmetric cutoff \(\chi\) that is one where all \(|x_i|<R/2\), is zero unless all \(|x_i|<R\), and satisfies \(|\nabla\chi|\le c/R\). The eigenvalue equation gives \(\langle\chi\Psi,(H_{n-1}-E_{n-1})\chi\Psi\rangle=\frac12\int|\nabla\chi|^2|\Psi|^2\), and \(\Phi\) has the energy \(E_{n-1}+O(R^{-2})\). In (A.1) the term of order \(1/R\) is negative, and it dominates for large \(R\).

(b) With \(M\) nuclei, the one-electron operator is a mean of hydrogen operators,
\[
 -\tfrac12\Delta-V=\frac1M\sum_a\Bigl(-\tfrac12\Delta-\frac{MZ_a}{|x-R_a|}\Bigr).
\]
By the hydrogenic spectrum, the \(k\)-th shell of the operator with charge \(MZ_a\) has \(2k^2\) spin orbitals of energy \(-(MZ_a)^2/(2k^2)\), so a full shell contributes \(-(MZ_a)^2\) for every \(k\). The first \(K\) shells hold at least \(2K^3/3\) electrons. Without the repulsion, the energy is that of a one-body density matrix of trace \(n\) whose eigenvalues are at most one, and no such matrix has less energy than the \(n\) lowest spin orbitals. Hence
\[
 0\ge E_n\ge-M\sum_aZ_a^2\,\bigl\lceil(3n/2)^{1/3}\bigr\rceil .\qquad\square
\]

\subsection{A.2\enspace The supporting line and the minimizers}

\textbf{The supporting line.} Let \(q_0\ge N\) be strictly bound. For integers \(q\ge N\) define
\[
 s(q)=\max_{0\le p<N}\frac{E_q-E_p}{q-p}.
\]
Every \(p<N\) satisfies \(p\le q_0-1\), and hence \(E_p\ge E_{q_0-1}>E_{q_0}\) and \(s(q_0)<0\). By Lemma~A.1(b), \(s(q)\to0\) as \(q\to\infty\). Therefore \(s\) has a least value \(\lambda<0\). Let \(q\) and \(p\) attain it, and let \(L\) be the line of slope \(\lambda\) through \((p,E_p)\) and \((q,E_q)\).

The line lies below all the energies. For \(i<N\) this is the inequality \(\frac{E_q-E_i}{q-i}\le\lambda\). For \(j\ge N\) some \(i<N\) has \(\frac{E_j-E_i}{j-i}=s(j)\ge\lambda\), and therefore \(E_j\ge E_i+\lambda(j-i)\ge L(j)\). Since \(L\) touches the energies at \(p<N\le q\), we have \(\underline E(N)=L(N)\).

Let \(d_n=E_n-L(n)\ge0\), and call \(n\) a \emph{contact} if \(d_n=0\). There are finitely many contacts, because \(d_n/n\to-\lambda>0\). Every contact \(n\ge1\) is strictly bound:
\[
 E_{n-1}-E_n=-\lambda+d_{n-1}>0 .
\]

\textbf{The minimizers.} The mean and the energy of an ensemble depend only on the probabilities \(p_n\) of the counts and on the normalized states \(\Gamma_n\) of \(n\) electrons with \(p_n>0\). If the mean is \(N\), then \(\sum_np_nL(n)=L(N)\), and the energy is
\[
 L(N)+\sum_{p_n>0}p_n\bigl(d_n+\operatorname{Tr}((H_n-E_n)\Gamma_n)\bigr). \tag{A.2}
\]
Every term of the sum is nonnegative. The contacts \(p\) and \(q\) have ground states (or the vacuum), and their mixture with mean \(N\) has the energy \(L(N)\). The minimum is therefore attained and equals \(\underline E(N)\). By (A.2) the minimizers are exactly the ensembles of mean \(N\) whose occupied counts are contacts with all \(\Gamma_n\) in the ground space. This proves the first part of Theorem~1.

\textbf{The plateau.} Suppose that no integer \(q\ge N\) is strictly bound, and let \(E_*=\inf_nE_n\). By Lemma~A.1(a), \(E_n=E_*\) for all \(n\ge\lceil N\rceil-1\). The first count with this energy is \(N_{\max}\), since that count is strictly bound and no later one is. Hence \(E_*=E_{N_{\max}}\), the ground state at \(N_{\max}\) exists, and \(N_{\max}<N\).

Every ensemble has at least the energy \(E_*\). Let \(n\ge N\). We mix the ground state at \(N_{\max}\) with states of \(n\) electrons whose energies tend to \(E_n=E_*\), in the proportions that give the mean \(N\); this shows that the infimum is \(E_*\). The same mixtures of the integer energies show \(\underline E(N)\le E_*\), and the constant \(E_*\), which lies below all the energies, gives equality. If \(n\) electrons have a ground state, one such mixture attains the infimum. Conversely, a minimizer at mean \(N\) occupies some count \(n\ge N\), and its energy is \(E_*\) only if its states of \(n\) electrons are ground states. No such count is strictly bound. This proves the second part of Theorem~1.\unskip\nobreak\hfill\penalty50\hskip1em\null\nobreak\hfill\(\square\)

\needspace{10\baselineskip}\section{Appendix B: The potential of a density at a real mean}\label{app-B}

\textbf{Main statement.} Theorem~2 and the corollary. The density of every attained ground ensemble is represented by a potential in the class \(\mathcal C\) of Section~1.1, which is unique up to a constant, equals \(-V\) plus a locally bounded function, and is smooth away from the nuclei. The representing ensemble can be chosen as a stationary mixture of determinants with \(\lfloor N\rfloor\) or \(\lceil N\rceil\) electrons. Uniqueness holds against every representing ensemble, without an assumption on its kinetic energy.

\textbf{Outline of the proof.} We compare the density with nearby densities that may also differ from it in mass. The least kinetic energy then has a linear lower bound, which gives the equations of the orbitals and the potential (Section~B.2). The occupations of the minimizing matrix are rounded to give a mixture of determinants (Section~B.3). A competing ground ensemble of the same density has finite kinetic energy, and the comparison of two matrices, together with the positive lowest orbital, gives uniqueness (Section~B.4). Section~B.5 relates Fock ensembles to their one-body matrices, and Section~B.6 proves the local regularity of the potential. The companion article (Amin 2027a) supplies positivity and regularity for strictly bound integer counts; Section~B.7 extends the needed local properties to every attained count.

\subsection{B.1\enspace The density of a ground ensemble}

By Appendix~A a ground ensemble in the binding regime occupies finitely many counts, and every occupied count except the vacuum is strictly bound. Each ground space has finite dimension, so the density at each count is a finite mixture of densities of ground states. By Theorem~1 of the companion article (Amin 2027a) each of these densities is continuous and positive at every point, including the nuclei. Because \(N>0\), at least one of them has positive weight. The density estimates of the companion article apply at each occupied count, and therefore
\[
 \rho>0,\quad \int\rho=N,\quad \sqrt\rho\in H^1,\quad
 \Delta\rho\in L^1,\quad \Delta\rho+4V\rho\in L^\infty.
\]
The bound on the gradient of \(\sqrt\rho\) follows by taking the Euclidean norm of the vector of weighted square roots. The other bounds add linearly. The density is Lipschitz, smooth away from the nuclei, and exponentially decaying, with constants that depend on the mixture. On a compact set \(K\) the upper bound on \(\Delta\rho\) and \(\min_K\rho>0\) give \(\Delta\rho\le C_K\rho\). These are the local hypotheses used below.

\subsection{B.2\enspace From the least kinetic energy to the potential}

We adapt the construction of the companion article at a fixed number of electrons to a variable mass. The density \(\rho\) stays fixed, while the densities compared with it may have a different mass. This sets the Fermi energy to zero, allows one-sided variations of each occupation, and leaves room for a second-order correction of the occupations even when infinitely many orbitals are occupied.

Let \(\rho\) be any continuous, strictly positive density of finite mass \(N>0\) with \(\sqrt\rho\in H^1\), \(\Delta\rho\in L^1_{\rm loc}\), and \(\Delta\rho\le C_K\rho\) on every compact set \(K\). These hypotheses apply to all attained ground ensembles by B.1 and B.7. The stronger local density estimates enter the regularity of the potential in B.6. Define
\[
 T_s(\sigma)=\inf_{\rho_\gamma=\sigma}T(\gamma),\qquad
 T(\gamma)=\tfrac12\operatorname{Tr}(-\Delta\gamma),
\]
over positive trace-class spatial matrices \(\gamma\le2\) of finite kinetic energy. Necessarily \(\operatorname{Tr}\gamma=\int\sigma\). Averaging \(\gamma\) with its complex conjugate preserves the kinetic energy, the bounds, and the density, so real matrices suffice for the construction of the potential.

\textbf{The linear bound.} Let
\[
 Y=\{u\in L^\infty\cap H^1_{\rm loc}\mid\sqrt\rho\,\nabla u\in L^2\},
 \qquad \|u\|_Y=\|u\|_\infty+\|\sqrt\rho\,\nabla u\|_2 .
\]
This real normed algebra contains the constants. The function \(u\mapsto T_s((1+u)\rho)\) is convex, because matrices can be mixed. It is also bounded above on the ball \(\|u\|_Y\le\frac12\). To see this, let \(\sigma=(1+u)\rho\). The norm \(\|\nabla\sqrt\sigma\|_2\) is uniformly bounded there by the product rule. We divide space into slabs of width of order \(1/L\) and take the sum over \(k\in\mathbb Z\) of the rank-one matrices of
\[
 \cos\bigl(\tfrac\pi2(Lx_1-k)\bigr)\sqrt{\sigma(x)}\quad\text{for }|Lx_1-k|\le1,\qquad 0\text{ otherwise.}
\]
The squared cosines sum to one. The matrix therefore has density \(\sigma\), trace \(\int\sigma\), and kinetic energy \(\tfrac12\|\nabla\sqrt\sigma\|_2^2+\pi^2L^2\int\sigma/8\). The functions with even \(k\) have disjoint supports, as do those with odd \(k\), so the norm of the matrix is at most twice the largest mass in a slab. Since \(\sigma\le3\rho/2\) and the marginal of \(\rho\) along \(x_1\) is absolutely continuous, one large \(L\) makes this norm at most two for all \(\sigma\) in question.

A convex function that is bounded above near zero is continuous there. Separating its epigraph at zero gives a continuous real linear functional \(\ell\) on \(Y\) with
\[
 T(\gamma)-T_s(\rho)\ \ge\ \ell(\rho_\gamma/\rho-1) \tag{B.1}
\]
whenever this relative change belongs to \(Y\).

\textbf{The minimizer.} There is a real minimizer \(\gamma_0\) at the density \(\rho\). Let \(\gamma_k\) be a minimizing sequence, and let \(B\) be a weak-star limit of \((1-\Delta)^{1/2}\gamma_k(1-\Delta)^{1/2}\) in the trace class. Then \(\gamma_0=(1-\Delta)^{-1/2}B(1-\Delta)^{-1/2}\). Rank-one test operators give the bounds \(0\le\gamma_0\le2\), finite-rank ones give lower semicontinuity of the kinetic energy, and the density is preserved because \(a(1-\Delta)^{-1/2}\) is compact for every bounded \(a\) of compact support. The integral of the density recovers the full trace.

\textbf{The orbital equations.} Write \(\gamma_0=\sum_in_i|\varphi_i\rangle\langle\varphi_i|=2P+G\), where only positive occupations are listed and \(P\) projects onto the space \(F=\ker(\gamma_0-2)\) of full orbitals. Then \(\dim F\le N/2\), \(PG=0\), and \(d=2-\|G\|>0\) by compactness.

Let \(\mathcal D=\sqrt\rho\,Y\subset H^1\). Since \(\rho\) is locally bounded above and away from zero, bounded \(H^1\) functions of compact support belong to \(\mathcal D\). The occupied orbitals belong to it as well, because \(n_i\varphi_i^2\le\rho\) and
\[
 \sqrt\rho\,\nabla(\varphi_i/\sqrt\rho)=\nabla\varphi_i-(\varphi_i/\sqrt\rho)\nabla\sqrt\rho .
\]
On \(\mathcal D\) define
\[
 q(a,b)=\tfrac12\int\nabla a\cdot\nabla b-\ell(ab/\rho).
\]
By (B.1), an admissible change of \(\gamma_0\) of finite rank with factors in \(\mathcal D\) cannot lower the energy computed with \(q\). We use three such changes.

\begin{enumerate}
\tightlist
\item
  We add a small multiple of the projection onto a vector of \(\mathcal D\cap F^\perp\). This gives \(q\ge0\) on \(\mathcal D\cap F^\perp\).
\item
  We remove a small multiple of the projection onto an occupied orbital. This gives \(q(\varphi_i,\varphi_i)\le0\), and the same inequality on all of \(F\). In particular every partially occupied orbital is a null vector of the nonnegative form \(q\) on \(\mathcal D\cap F^\perp\).
\item
  We rotate a full orbital into an unoccupied or partially occupied one. For unit vectors \(\phi\in F\) and \(\psi\in\mathcal D\cap F^\perp\), we replace \(d|\phi\rangle\langle\phi|\) in \(\gamma_0\) by \(d\) times the projection onto \(\cos t\,\phi+\sin t\,\psi\). The rest of \(\gamma_0\) is nonnegative and at most \(2-d\) on \(\mathbb R\phi\oplus F^\perp\), and the other full orbitals are unaffected. The change is admissible for both signs of \(t\), and this gives \(q(\phi,\psi)=0\).
\end{enumerate}

Diagonalizing \(q\) on \(F\) now yields
\[
 q(a,\varphi_i)=\varepsilon_i\langle a,\varphi_i\rangle,\qquad
 \varepsilon_i\le0,\qquad \varepsilon_i=0\ \text{if }n_i<2,
 \qquad q(a,a)\ge\sum_{i\in F}\varepsilon_i|\langle a,\varphi_i\rangle|^2 .
 \tag{B.2}
\]
Here \(i\in F\) refers to the chosen basis of \(F\). If \(F\) is zero, only the nonnegative form and its null vectors are needed.

\textbf{The potential.} Let \(\tau=\tfrac12\sum_in_i|\nabla\varphi_i|^2\) and \(e=\sum_in_i\varepsilon_i\varphi_i^2\), and let an index \(G\) denote the contribution of the orbitals that are not full. For fixed \(u\in Y\) let \(m_t=\sqrt{1+tu}\) and consider
\[
 \gamma_t=2(1-Ct^2)P+m_tGm_t .
\]
With respect to \(F\) and \(F^\perp\), the blocks of the second term have norms of at most \(At^2\) on \(F\), \(A|t|\) off the diagonal, and \(2-d/2\) on \(F^\perp\) for small \(|t|\), because \(PG=0\) and \(\|m_t-1\|_\infty=O(|t|)\). If \(2C\ge A+2A^2/d\), completing the square gives \(\gamma_t\le2\), and \(\gamma_t\) is positive for small \(t\). Its relative density change is \(tu\rho_G/\rho-Ct^2\rho_{2P}/\rho\), which belongs to \(Y\) because \(\rho_G=\rho-\rho_{2P}\). The product rule gives
\[
 T(m_tGm_t)=T(G)+t\int u\tau_G+\tfrac t4\int\nabla u\cdot\nabla\rho_G
 +\tfrac{t^2}8\int\frac{\rho_G|\nabla u|^2}{1+tu}.
\]
All sums converge, because the kinetic energy is finite and \(\sum_{i\notin F}n_i|\varphi_i||\nabla\varphi_i|\le\sqrt{\rho_G}\sqrt{2\tau_G}\).

We use (B.1) for both signs of \(t\). The linear coefficient then determines \(\ell(u\rho_G/\rho)\). Adding the finitely many equations (B.2) for the full orbitals, tested with \(u\varphi_i\) and weighted by \(n_i\), gives
\[
 \ell(u)=\int u(\tau-e)+\tfrac14\int\nabla u\cdot\nabla\rho,\qquad
 v=\frac{\Delta\rho/4-\tau+e}{\rho}. \tag{B.3}
\]
In this way \(\ell\) is never evaluated on an infinite sum of orbitals. For \(u\in Y\) of compact support, mollification and dominated convergence give \(\ell(u)=-\int uv\rho\). Thus \(v\in L^1_{\rm loc}\), \(v\le C_K/4\) on \(K\), and \(q\) agrees with the form (3) of the potential \(v\) when one factor has compact support. For densities in the binding regime, \(v\rho\in L^1\) by (B.3) and B.1.

\textbf{The lowest orbital.} The lowest occupied energy \(\varepsilon_*\) exists, because there are at most \(\dim F+1\) levels. By (B.2) it is the least value of \(q(a,a)\) over normalized \(a\in\mathcal D\). The absolute value of a real minimizing orbital has the same energy, and this gives a nonnegative weak eigenfunction \(g\). On any ball it satisfies \(-\Delta g+cg\ge0\) for some \(c\ge0\), by the local upper bound for \(v\). By the weak Harnack inequality and connectedness, \(g\) has a positive lower bound on every compact set. The quotient of the original orbital and \(g\) is then locally in \(H^1\) and takes only the values \(\pm1\), so it is constant. We may therefore take \(g\) itself as this orbital.

\textbf{Lower bound and closure.} Let \(\zeta\) be real, smooth, and of compact support. Testing the equation of \(g\) with \(\zeta^2/g\) gives
\[
 q_v(\zeta)-\varepsilon_*\|\zeta\|_2^2
 =\tfrac12\|g\nabla(\zeta/g)\|_2^2 .
\]
The form is therefore bounded below, and it is closable: if \(\zeta_k\to0\) in \(L^2\) and the weighted gradients are Cauchy, their limit vanishes on every ball, by division by \(g\) and the closedness of the weak gradient, and hence everywhere. The same identity extends to the form domain and shows that the level \(\varepsilon_*\) is simple. Bounded \(H^1\) functions of compact support are in the domain of the closure \(\bar q_v\), by mollification and dominated convergence with respect to \(|v|\).

\textbf{The ground ensemble.} For a smooth cutoff \(\chi\) of compact support, (B.2) with \(a=\chi^2\varphi_i\) yields
\[
 \bar q_v(\chi\varphi_i)=\varepsilon_i\|\chi\varphi_i\|_2^2
                  +\tfrac12\int|\nabla\chi|^2\varphi_i^2. \tag{B.4}
\]
Applied to differences of growing cutoffs, this shows that \(\chi\varphi_i\) converges to \(\varphi_i\) in the form norm, and testing against smooth functions of compact support gives \(h_v\varphi_i=\varepsilon_i\varphi_i\) for the operator \(h_v\) of the closed form. The lower bound in (B.2) passes to the whole form domain by density, and to complex functions by splitting them into real and imaginary parts. Thus \(h_v\) has precisely the negative eigenvalues listed in (B.2), their orbitals are full, and \(h_v\) is nonnegative on \(F^\perp\). For every positive trace-class \(\gamma\le2\), at any finite mass, the sum of these bounds gives
\[
 \operatorname{Tr}(h_v\gamma)\ \ge\
 2\sum_{i\in F}\varepsilon_i
 =\operatorname{Tr}(h_v\gamma_0). \tag{B.5}
\]
Here and below the trace of a form is taken after a constant shift to a nonnegative operator, and it may be \(+\infty\). Competitors of infinite kinetic energy are therefore included, and \(\gamma_0\) is a ground state in the potential \(v\). The argument holds for every real minimizer of the kinetic energy with the same \(\ell\), and (B.3), tested with functions of compact support, shows that all of them belong to the same potential \(v\).

\subsection{B.3\enspace From occupations to a stationary ensemble}

Every Fock state of finite mean has a positive spin-summed one-body matrix, which is at most two by the Pauli principle. Its trace is the mean, and the expectation of the sum of the one-body Hamiltonians is its form trace (Section~B.5).

Conversely, let \(\gamma\) be any such matrix of trace \(N\). We list each spatial eigenvector of positive occupation twice, once for each spin, with the weights \(n_i/2\le1\), and lay half-open intervals of these lengths end to end in \([0,N)\). For \(U\) uniform on \([0,1)\), we select all intervals that contain a point \(U+j\) with an integer \(j\ge0\). An interval is selected at most once, with a probability equal to its length. The number of selected intervals is \(\lfloor N\rfloor\) or \(\lceil N\rceil\), the latter with probability \(N-\lfloor N\rfloor\) when \(N\) is not an integer. There are countably many finite selections, and the corresponding mixture of determinants realizes \(\gamma\), including its kinetic energy and its form traces.

We apply this construction to \(\gamma_0\). Every determinant fills all negative spin orbitals and contains in addition only orbitals at zero. It is therefore an eigenstate, and by (B.5) it minimizes the energy at its own number of electrons. The mixture commutes with both the number operator and the Hamiltonian. If the trace is not an integer, some level is partially occupied, and by (B.2) it lies at zero. This level need be neither isolated nor of finite multiplicity, and the determinants need not have the same electron counts as the interacting ensemble. Because every one-body matrix is realized in this way, minimization at a fixed mean over Fock ensembles and over one-body matrices are equivalent.

\subsection{B.4\enspace Uniqueness}

Let \(w\in\mathcal C\) have a ground ensemble with the density \(\rho\) at the same mean. Let \(\gamma'\) be the real part of its spin-summed matrix. It has the same energy and density and the same kinetic energy, which might be infinite.

\textbf{How a competitor fills its levels.} Let \(r(t)=\operatorname{rank}1_{(-\infty,t)}(h_w)\) and \(\mu=\sup\{t\mid2r(t)\le N\}\). This number is finite, because \(h_w\) is bounded below and the space has infinite dimension, and monotone convergence of the spectral projections gives \(2r(\mu)\le N\). Separating positive and negative parts shows that every matrix of mass \(m\) has at least the energy \(\mu m-2\operatorname{Tr}(h_w-\mu)_-\). At \(m=N\) this value can be approached: we fill all levels below \(\mu\) and spread the remaining trace, with occupations of at most two, over finitely many vectors in the range of \(1_{[\mu,\mu+\eta)}(h_w)\) for small \(\eta>0\), which has enough dimensions by the definition of \(\mu\). A minimizer therefore attains equality, and both the holes below \(\mu\) and the occupation above \(\mu\) must vanish:
\[
 \gamma'=2\,1_{(-\infty,\mu)}(h_w)+D,\qquad
 0\le D\le2,\qquad \operatorname{ran}D\subset\ker(h_w-\mu).
 \tag{B.6}
\]
This describes all minimizing matrices, for \(h_v\) as well. We can therefore take real occupied eigenvectors \(\psi_i\) of \(\gamma'\) with occupations \(a_i>0\) and levels \(\eta_i\) between \(\inf\sigma(h_w)\) and \(\mu\). The levels are bounded, and \(a_i\psi_i^2\le\rho\).

\textbf{The orbitals of a competitor are locally in \(H^1\).} We show that every real, locally bounded function \(u\) in the domain of the closed form of \(h_w\) belongs to \(H^1_{\rm loc}\). We shift the form to a nonnegative form \(Q\). On real bounded \(H^1\) functions of compact support the integral formula holds, by mollification as above, and the gradient rule for Sobolev functions gives
\[
 Q(y\wedge z)+Q(y\vee z)=Q(y)+Q(z) .
\]
Let \(u_k\) be smooth real functions of compact support that approximate \(u\) in the form norm. For a compact set \(K\) let \(b=m\theta\), where \(\theta\ge0\) is smooth, of compact support, and equal to one near \(K\), and \(m\) is a bound for \(|u|\) on the support of \(\theta\). The clipped functions \(z_k=(u_k\wedge b)\vee(-b)\) satisfy \(Q(z_k)\le Q(u_k)+2Q(b)\). Since \(|z_k|\le b\) and \(w\) is locally integrable, this bounds \(\|\nabla z_k\|_2\). Their limit in \(L^2\) agrees with \(u\) on \(K\), and the claim follows by weak compactness.

Thus every \(\psi_i\) is locally in \(H^1\), and its equation holds in the ordinary weak sense against bounded \(H^1\) functions of compact support. To see this, we insert a cutoff that equals one near the support of the test function. Multiplication by a smooth cutoff \(\chi\) is bounded in the form norm, by the localization identity for the pair \(\chi,\sqrt{1-\chi^2}\) after scaling \(\chi\) so that \(|\chi|\le\frac12\). Approximation by smooth functions and locality then allow the cutoff to be inserted on \(\psi_i\). Both factors are now bounded \(H^1\) functions of compact support.

\textbf{Finite kinetic energy.} We apply (B.4) for \(w\) and sum with the weights \(a_i\). For each smooth cutoff \(\chi\) of compact support,
\[
 T(\chi\gamma'\chi)+\int w\chi^2\rho
  =\int\chi^2\sum_i a_i\eta_i\psi_i^2
    +\tfrac12\int |\nabla\chi|^2\rho. \tag{B.7}
\]
The potential terms converge absolutely, because \(\int|w|\chi^2\rho<\infty\), and the right side is finite. The lower bound \(h_w\ge c=\inf\sigma(h_w)\), tested with \(\chi\sqrt\rho\), bounds the same potential term from below. We take cutoffs \(\chi_R\le1\) that equal one on \(B_R\) and have gradients of order \(1/R\). Counting the gradients first on a fixed ball, and then letting the ball grow, yields
\[
 T(\gamma')\le
 \tfrac12\|\nabla\sqrt\rho\|_2^2+\operatorname{Tr}(h_w\gamma')-cN
 <\infty .
\]
The right side is finite because \(\sqrt\rho\in H^1\), the minimizing energy \(\operatorname{Tr}(h_w\gamma')\) is finite, and \(h_w\) is bounded below. This is (12).

\textbf{Comparison at equal density.} Let \(0\le\gamma\le2\) have finite kinetic energy and the density \(\rho\). By the same argument with compact supports, its cut-down \(\chi_R\gamma\chi_R\) has the energy \(T(\chi_R\gamma\chi_R)+\int w\chi_R^2\rho\). Its mass tends to \(N\), so the lower bound that precedes (B.6) tends to \(\operatorname{Tr}(h_w\gamma')\). We subtract (B.7), whose right side has the same limit. Both kinetic terms converge, by the product rule and the bound on the gradient of the cutoff, and the result is \(T(\gamma)\ge T(\gamma')\). Hence \(\gamma'\) minimizes the kinetic energy at the density \(\rho\), and by Section~B.2 it is also a ground state in the potential \(v\). The integral \(\int w\rho\) over all space is never used.

\textbf{One constant.} By (B.6), every eigenspace of \(\gamma'\) with positive occupation is finite-dimensional and invariant under both \(h_v\) and \(h_w\). The simple, positive lowest orbital \(g\) of \(h_v\) belongs to one such space \(E\), because every minimizing matrix either fills the lowest level or, if the Fermi energy is this level, is supported there. We subtract the two local equations on \(E\). Multiplication by \(w-v\) acts on \(E\) as the symmetric matrix \((h_w-h_v)|_E\). In a basis that diagonalizes this matrix, each basis function vanishes wherever \(w-v\) differs from its eigenvalue. Since \(g>0\), some basis function is nonzero at almost every point, and \(w-v\) takes only finitely many values almost everywhere. It is also locally in \(H^1\), as the quotient of \((h_w-h_v)g\in E\) and \(g\), which has positive lower bounds on compact sets. A Sobolev function with finitely many values has zero gradient almost everywhere, and since \(\mathbb R^3\) is connected, \(w-v\) is a single constant.

\textbf{Shifts and the Fermi energy.} Adding a constant \(s\) to the potential adds \(sN\) to every energy at the mean \(N\) and shifts all levels and admissible Fermi energies by \(s\). At a noninteger mean a partially filled level fixes the Fermi energy for a given potential. At a closed shell a gap may allow an interval. These shifts do not change the supporting slopes of the interacting energy in Appendix~A. A jump of that slope is the difference of the two one-sided derivatives of the convex envelope, which need not be given by adjacent integer energies.

\subsection{B.5\enspace Fock ensembles and their one-body matrices}

This section relates an arbitrary normal Fock ensemble, pure or mixed, to its spin-summed one-body matrix. It justifies the first step of Section~B.3 and extends the comparison in (B.5) to every ensemble.

\textbf{The form of the Hamiltonian.} Let \(w\in\mathcal C\), and choose a shift \(s\) for which the closed one-body form represents a nonnegative self-adjoint operator \(A=h_w+s=-\tfrac12\Delta+w+s\). It acts as the identity on the two spin states. For \(j\) electrons let \(A_j=\sum_{i=1}^jA^{(i)}\), restricted to antisymmetric wavefunctions, where \(A^{(i)}\) acts on electron \(i\). The vacuum has zero energy. The closed form of \(A_j\) is the sum of the forms of the \(A^{(i)}\).

This closed form is also the closure of its restriction to smooth antisymmetric functions of compact support. Finite spectral cutoffs in each factor approximate any vector in the sum form norm, by monotone convergence of the spectral integrals. On each cutoff space the products of one-electron functions are dense and the forms are bounded. We approximate the factors by smooth functions of compact support and then antisymmetrize. Permutations preserve the sum of the forms, so antisymmetrizing is continuous in this norm. Conversely, a smooth function of compact support belongs to the domain of the sum, by Fubini's theorem and the local integrability of the potential.

\textbf{The reduced matrix.} Let \(\Gamma\) be a normal Fock ensemble with finite mean \(N\). Coherences between different counts do not contribute to the expectations below, and we drop them. For bounded spatial one-body operators \(B\), acting as the identity on spin, the expectation of \(\sum_{i=1}^jB^{(i)}\), summed over the counts \(j\), defines the spatial, spin-summed matrix \(\gamma\) of trace \(N\) by \(\operatorname{Tr}(B\gamma)\). For positive \(B\) the sum is at most \(N\|B\|\). For a spatial projection of rank one, the corresponding number operator counts its two spin copies and is at most two in every antisymmetric space. Hence \(0\le\gamma\le2\). Multiplication operators show that \(\gamma\) has the same spin-summed density as \(\Gamma\).

\textbf{Energies.} With the bounded truncations \(A\wedge m\), the expectation of the sum of one-electron energies is \(\operatorname{Tr}((A\wedge m)\gamma)\). As \(m\) increases, monotone convergence at each count and over the ensemble gives the full energy \(\operatorname{Tr}(A\gamma)\), possibly infinite. The energy without the shift is obtained by subtracting \(sN\) when the shifted trace is finite. The same argument with \(-\tfrac12\Delta\) in place of \(A\) gives the kinetic energy. In particular, if \(\gamma\) has finite kinetic energy, then every component of positive weight in the original ensemble has weak gradients in all electron coordinates, with finite summed kinetic energy. This is a statement about the original vectors, independent of any determinants that realize \(\gamma\).

\textbf{The determinants are stationary.} Let \(\chi_i(x,\sigma)\) be the occupied orthonormal spin orbitals of a selection of \(j\) intervals in Section~B.3, with the levels \(\varepsilon_i\) and continuous spatial factors. The normalized determinant is
\[
 \Psi(X,\sigma)=\frac1{\sqrt{j!}}\sum_{\pi\in S_j}
   \operatorname{sgn}(\pi)\prod_{\ell=1}^j\chi_{\pi(\ell)}(x_\ell,\sigma_\ell).
\]
By orthonormality only the \(j!\) diagonal terms contribute to its squared norm, each with the value one before the factor \(1/j!\). The one-electron Hamiltonian of electron \(a\) takes \(\Psi\) to
\[
 G_a(X,\sigma)=\frac1{\sqrt{j!}}\sum_{\pi\in S_j}
   \operatorname{sgn}(\pi)\,\varepsilon_{\pi(a)}
        \prod_{\ell=1}^j\chi_{\pi(\ell)}(x_\ell,\sigma_\ell),
\]
which is in \(L^2\) for each spin component. The level that appears depends on the permutation, so \(\Psi\) need not be an eigenfunction for each electron separately. For every fixed set of positions of the other electrons, \(\Psi\) as a function of \(x_a\) is a finite linear combination of the occupied orbitals, with coefficients given by their continuous representatives. The one-electron equations therefore hold in the weak sense: if \(q_v\) is the closed form, \(f\) and \(g\) are these functions of \(x_a\) for \(\Psi\) and \(G_a\), and \(\theta\) is a smooth test function of compact support, then
\[
 q_v(f+\theta)-q_v(f-\theta)=4\operatorname{Re}\langle g,\theta\rangle .
\]
Every permutation contains each selected level exactly once, and hence \(\sum_aG_a=\lambda\Psi\) with \(\lambda=\sum_{i=1}^j\varepsilon_i\). The vacuum is included with \(\lambda=0\).

For every shift \(s\) that makes the one-body form nonnegative, the closed form of \(j\) electrons contains the determinant, since each factor belongs to the one-body form domain. Each level is shifted by \(s\), so the sum is \(\lambda+js\) for every permutation. Approximating products in the form norm and antisymmetrizing, we find that the determinant has this energy and satisfies the eigenvalue equation against every smooth antisymmetric test function \(\Theta\) of compact support: the difference of the form at \(\Psi+\Theta\) and \(\Psi-\Theta\) is \(4(\lambda+js)\operatorname{Re}\langle\Psi,\Theta\rangle\).

\textbf{Comparison with every ensemble.} The mixture of determinants and its probabilities do not depend on the shift. Its matrix is \(\gamma_0\), which fixes its density and mean. If the energy of \(\gamma_0\) is \(E\), the shifted energy of the ensemble is \(E+sN\), finite and nonnegative for each admissible shift. By (B.5) and the identity for the energies, the mixture minimizes among all normal Fock ensembles of the same mean, including those of infinite energy.

Conversely, suppose that an ensemble \(\Gamma\) minimizes for a potential \(w\in\mathcal C\), and let \(\gamma\) be its reduced matrix. Every admissible matrix of finite shifted energy is realized by a mixture of determinants, as in Section~B.3, with the same shifted energy. Matrices of infinite shifted energy cannot improve on a finite-energy competitor. Thus \(\gamma\) minimizes among matrices for \(w\). Section~B.4 shows that its kinetic energy is finite and that it is a minimizing matrix for both potentials, and the identity for the kinetic energy carries this finiteness back to the original vectors in \(\Gamma\). The common occupied eigenspace then gives the uniqueness of the potential up to one constant. This proves the corollary and the uniqueness in Theorem~2.

\subsection{B.6\enspace The potential keeps the poles of the nuclei}

This section proves the local regularity in Theorem~2. Let \(\rho\) be a positive density, Lipschitz on compact sets, with \(\sqrt\rho\in H^1\), \(\Delta\rho+4V\rho\) bounded on compact sets, and smooth away from the nuclei. Sections~B.1 and B.7 establish these properties for every attained ground ensemble. Let \(v\), \(\varphi_i\), \(n_i\), and \(\varepsilon_i\) be as in Section~B.2, with the Fermi level at \(\mu=0\). The orbital equations and the lower bound (B.2) hold, and by (B.3)
\[
 v\rho=\tfrac14\Delta\rho-\tfrac12\sum_in_i|\nabla\varphi_i|^2+\sum_in_i\varepsilon_i\varphi_i^2 .        \tag{B.8}
\]
We show that \(v+V\) is bounded on compact sets and that, away from the nuclei, \(v\) agrees almost everywhere with a smooth function. Moreover, every occupied \(\varphi_i\) is continuous, and one of them has no zero. It follows that \(v\) is in \(L^p_{\rm loc}\) for \(1\le p<3\) and locally in the Kato class. The argument uses the finite set of full orbitals but not the value of the trace.

\subsubsection{B.6.1\enspace The lowest orbital has no zero}

Let \(\varphi\) be an occupied orbital with the lowest energy \(\varepsilon\). By the lower bound (B.2) and Bessel's inequality, the form \(Q(a)=\frac12\int|\nabla a|^2+\int(v-\varepsilon)a^2\) is not negative on bounded \(a\in H^1\) of compact support. For cutoffs \(\chi_k\to1\) with \(|\nabla\chi_k|\le C/k\),
\[
 Q(\chi_k|\varphi|)\le Q(\chi_k\varphi)=\tfrac12\int|\nabla\chi_k|^2\varphi^2\to0 .
\]
By the Cauchy--Schwarz inequality for \(Q\) the function \(|\varphi|\) solves the equation of \(\varphi\). On a ball \(v\le C\), and therefore \(\Delta|\varphi|\le2(C-\varepsilon)|\varphi|\). It is enough to show the following.

\textbf{A lower bound.} \emph{Let \(g\ge0\) be a locally integrable function on \(\mathbb R^3\) that is not zero almost everywhere, and let \(\Delta g\le C_Bg\) hold in the sense of distributions on every ball \(B\), with a constant \(C_B\ge0\). Then \(g\) has a positive lower bound on every ball.}

\smallskip\noindent \emph{Proof.} First let \(g\) be smooth, and let \(m(r)\) be its average over the sphere of radius \(r\) about a point of \(B\). Then \((r^2m')'\le Cr^2m\), and hence \(m(r)\le m(0)+\frac{Cr^2}6\max_{[0,r]}m\). For small \(r\) this gives \(m(r)\le2m(0)\): the average of \(g\) over a small ball is at most twice the value at the center. Averages over smaller balls carry this over to every \(g\), for almost every center. If \(g\) has a positive integral over every ball about some point, it therefore has a positive lower bound near this point. The set of these points is closed by definition, and by what we have shown it is open. It is not empty, so it is \(\mathbb R^3\). A given ball is covered by finitely many small ones.\unskip\nobreak\hfill\penalty50\hskip1em\null\nobreak\hfill\(\square\)

\subsubsection{B.6.2\enspace An equation without the potential}

Let \(\mathcal U=(\sqrt{n_i}\,\varphi_i)_i\), with values in a Hilbert space, so that \(|\mathcal U|^2=\rho\). Let \(u=\mathcal U/\sqrt\rho\), so that \(|u|=1\), and let \(W=\sum_a|\partial_au|^2\). The vectors \(e_i\) belong to the coordinates. Let \(S\) be the operator \(\sum_{i\in F}\varepsilon_i|e_i\rangle\langle e_i|\), where \(F\) is the finite set of full orbitals. Then \(S\,\mathcal U=(\varepsilon_i\sqrt{n_i}\,\varphi_i)_i\), because all other levels are zero. Together the orbital equations are \(-\frac12\Delta\mathcal U+v\,\mathcal U=S\,\mathcal U\). From \(\langle u,\partial_au\rangle=0\) and (B.8),
\[
 v\rho=\tfrac14\Delta\rho-\tfrac12\big(\rho W+|\nabla\sqrt\rho|^2\big)+\rho\langle Su,u\rangle .     \tag{B.9}
\]
We insert \(\mathcal U=\sqrt\rho\,u\) into the equation and use (B.9). The potential and \(\Delta\rho\) drop out:
\[
 -\operatorname{div}(\rho\nabla u)=\rho\,(W-2\langle Su,u\rangle)\,u+2\rho\,Su .                       \tag{B.10}
\]
The equation holds against functions \(z\) that are bounded, have compact support, and have a gradient in \(L^2\). From here on only \(|u|=1\) and (B.10) are used, and \(\rho\) only has to be positive and Lipschitz on compact sets.

\subsubsection{B.6.3\enspace The strict inequality}

By Section~B.6.1 one coordinate \(p=\langle e,u\rangle\), \(|e|\le1\), satisfies \(m\le|p|\le1\) on a given ball, with \(m>0\). Let \(\kappa=m^2\). For \(f\) with values in a Hilbert space and support in the ball, we test (B.10) with
\[
 z=|f|^2\,\Phi(p)\,e,\qquad \Phi(p)=\frac p{(1+\kappa)p^2-\kappa} .
\]
On the ball \((1+\kappa)p^2-\kappa\ge\kappa^2\), and \(p\,\Phi(p)\ge1\) because \(p^2\le1\). The term with \(W\) in (B.10) therefore gives at least \(\int\rho W|f|^2\). For the gradient terms let \(w=(1+\kappa)p^2-\kappa\). Then \(\Phi'(p)=-((1+\kappa)p^2+\kappa)/w^2\), and completing the square in \(|f||\nabla p|\) gives
\[
 2|f||\nabla f|\,\frac{|p|}w|\nabla p|+|f|^2\Phi'(p)|\nabla p|^2\le\frac{p^2}{(1+\kappa)p^2+\kappa}|\nabla f|^2
 \le\frac1{1+\kappa}|\nabla f|^2 .
\]
The result is
\[
 \int\rho W|f|^2\le\frac1{1+\kappa}\int\rho|\nabla f|^2+C\int\rho|f|^2 .                             \tag{B.11}
\]
The factor of the first integral is less than one. The function \(\Phi\) is odd, so the sign of \(p\) does not matter.

\subsubsection{B.6.4\enspace Second derivatives}

Let \(u'\) and \(\rho'\) be \(u\) and \(\rho\) moved by \(t\) along a coordinate. They solve (B.10) with the same \(S\) and satisfy (B.11) with the same constants on a smaller ball. Let \(h=u'-u\), and let \(\eta\) be a cutoff. We subtract the two equations, tested with \(\eta^2h\). Since
\[
 \langle h,u'\rangle=\tfrac12|h|^2=-\langle h,u\rangle ,
\]
the squares of the gradients enter only as \(\frac12(\rho W+\rho'W')|\eta h|^2\). By (B.11) this costs at most \(\theta\int\rho|\nabla(\eta h)|^2\) with \(\theta<1\), up to a small multiple of this integral and \(C\int|h|^2\). The differences of \(\rho\) are at most \(C|t|\), and \(\|h\|\le C|t|\) in \(L^2\). Hence
\[
 \int|\nabla(\eta h)|^2\le Ct^2 .
\]
A bounded sequence of difference quotients has a weak limit in \(L^2\), and therefore all second derivatives of \(u\) are in \(L^2\) on compact sets.

\subsubsection{B.6.5\enspace Bounded gradients}

Now (B.10) holds almost everywhere:
\[
 \Delta u=-\frac{\nabla\rho}\rho\cdot\nabla u-Wu+2\langle Su,u\rangle u-2Su .                          \tag{B.12}
\]
By Rademacher's theorem \(\nabla\rho\) is bounded on compact sets. With cutoffs \(\zeta\) and \(\xi\), where \(\xi=1\) on the support of \(\zeta\), and with \(T=\sum_a|\partial_au|\), this gives \(|\Delta(\zeta u)|\le C\,(\xi+\xi T)^2\). The function \(\xi+\xi T\) is in \(H^1\) by Section~B.6.4. By Hardy's inequality the integrals of \(|\Delta(\zeta u)|/|x-c|^2\) are bounded uniformly in \(c\), and these integrals bound the gradient of \(\zeta u\). Therefore \(\nabla u\) is bounded on compact sets, also at the nuclei.

\textbf{The bound for \(v\).} By (B.9)
\[
 v+V=\frac1\rho\Big(\frac{\Delta\rho+4V\rho}4-\tfrac12\big(\rho W+|\nabla\sqrt\rho|^2\big)+\rho\langle Su,u\rangle\Big),
\]
and every term is bounded on compact sets.

\textbf{The orbitals.} The function \(\sqrt{n_i}\,\varphi_i=\sqrt\rho\,\langle e_i,u\rangle\) has a bounded gradient on compact sets, so it is continuous after a change on a null set. By Section~B.6.1 the absolute value of the orbital with the lowest energy has a positive lower bound on every ball, and this orbital has no zero.

\subsubsection{B.6.6\enspace Smoothness away from the nuclei}

Let \(\Omega\) be the complement of the nuclei. There \(\rho\) is smooth, and (B.12) has the form \(\Delta u=c\cdot\nabla u-Wu+2\langle Su,u\rangle u-2Su\) with smooth \(c\). Let \(\mathcal P\) be the class of all \(f\in L^2\) for which \(\int|f|^2/|x-c|^2\) is bounded uniformly in \(c\). It contains \(H^1\) by Hardy's inequality, and products with bounded functions stay in it. If \(\Delta w\) is in \(\mathcal P\), then \(\nabla w\) is bounded.

Suppose that the cutoffs of \(\nabla u\) on \(\Omega\) have bounded derivatives up to the order \(k\) and derivatives of the order \(k+1\) in \(L^2\). For \(k=0\) this is Section~B.6.5. By the product rule the derivatives of \(\Delta u\) of the order \(k+1\) are in \(L^2\), and so the derivatives of \(\nabla u\) of the order \(k+2\) are in \(L^2\). Then the derivatives of the order \(k+1\) are in \(H^1\subset\mathcal P\), and (B.12) puts the derivatives of \(\Delta u\) of the order \(k+1\) into \(\mathcal P\). The derivatives of \(\nabla u\) of the order \(k+1\) are therefore bounded. This is the case \(k+1\).

A function with derivatives of all orders in \(L^2\) on compact sets is smooth, because the integrals of its cutoffs against waves decay faster than every power. It is enough to apply this to the real functions \(W\) and \(\langle Su,u\rangle\). By (B.9) \(v\) is smooth on \(\Omega\), up to a null set.\unskip\nobreak\hfill\penalty50\hskip1em\null\nobreak\hfill\(\square\)

\subsection{B.7\enspace Attained ground states at the ionization threshold}

The proof that follows does not require a gap between the ground energy of an occupied sector and that of its predecessor. It supplies the density input for both parts of Theorem~2 and the corollary.

\textbf{A bound on attained counts.} Let \(\Psi\) be a normalized ground vector of \(H_n\), and put \(f_L(x)=\min\{\sqrt{1+|x|^2},L\}\) for \(L\ge1\). For \(g=\sqrt{f_L(x_i)}\), testing the ground equation gives
\[
 \langle g\Psi,(H_n-E_n)g\Psi\rangle=\tfrac12\int |\nabla g|^2|\Psi|^2\le\tfrac18.
\]
The other \(n-1\) electrons are antisymmetric even after this multiplication, so their energy is at least \(E_{n-1}\ge E_n\). The attraction of the nuclei is controlled by the one-electron form inequality \(-\Delta/2-V\ge -C/\sqrt{1+|x|^2}\). To see this, partition into a bounded neighborhood of the nuclei and its complement: on the neighborhood Hardy's inequality absorbs the singular attraction into the kinetic energy with a bounded remainder, and outside it the attraction is at most \(C/\sqrt{1+|x|^2}\). The squared partition adds only a bounded error supported in a compact set. Applied to \(g\Psi\), the inequality costs at most \(C\), since \(f_L\le\sqrt{1+|x|^2}\). The remaining pair terms therefore satisfy
\[
 \sum_{j\ne i}\int\frac{f_L(x_i)}{|x_i-x_j|}|\Psi|^2\le C+\tfrac18.
\]
Sum over the labels and take the monotone limit as \(L\to\infty\). Each unordered pair contributes at least one, since \(\sqrt{1+|x_i|^2}+\sqrt{1+|x_j|^2}\ge|x_i-x_j|\). Thus \(n(n-1)/2\le C'n\), where \(C'\) depends only on the nuclei. All attained positive counts are bounded, including those with no strict energy drop.

\textbf{A smaller ground state inherits a zero.} Fix a count \(n\ge1\), let \(E=E_n<0\), and consider normalized antisymmetric vectors \(u_j\), bounded in \(H^2\), with excess energy \(\langle u_j,(H_n-E)u_j\rangle\to0\). Suppose the vectors lose all their mass on bounded sets of the full configuration space and have a common slice zero: \(u_j(c,\cdot)=0\). There is an actual ground vector at a smaller positive count with energy \(E\) and the same tagged zero.

For the proof, pass to a subsequence on which the first-electron probabilities \(m_j(R)\) for \(B_R\) converge at every positive integer radius, to \(m(R)\). Choose integer radii \(R_j\to\infty\) slowly enough that \(m_j(2R_j)\to\sup_R m(R)\) and \(|c|<R_j\). With smooth \(\chi^2+\eta^2=1\), \(\chi=1\) on \(B_1\) and \(\chi=0\) outside \(B_2\), multiply each \(u_j\) by the product of \(\chi(x_i/R_j)\) on a subset of retained labels and \(\eta(x_i/R_j)\) on the rest. The squared norms of these localized vectors sum to one. The product rule supplies a uniform bound on the sum of their retained-variable squared Laplacian norms. The mean number of retained labels outside \(B_M\) is bounded by \(n[m_j(2R_j)-m_j(M)]\) for \(M<R_j\); its upper limit tends to zero as \(M\to\infty\). Thus the retained coordinates are tight in position.

Fix the discarded positions and spins. Almost every resulting pure slice is antisymmetric in the retained labels, belongs to \(H^2\) in their coordinates, and inherits the slice zero on each retained label. This follows from Fubini's theorem for the weak derivatives and from the continuous Hilbert-valued first-coordinate traces of \(H^2\). The squared partition costs \(O(R_j^{-2})\) in kinetic localization. The attraction on the discarded labels costs at most \(C/R_j\), and their kinetic energy and all repulsions involving them can be dropped. Consequently the sum, over sectors and discarded variables, of the slice excess energies is nonnegative and at most
\[
 \langle u_j,(H_n-E)u_j\rangle+O(R_j^{-1})\to0.
\]
Here a retained slice of count \(k\) has excess \(\langle t,(H_k-E)t\rangle\ge0\) because \(E_k\ge E_n\). The vacuum sector has excess \(-E\) times its squared norm, so its mass tends to zero. The full retained sector also has mass tending to zero: its mass on any bounded configuration set tends to zero by escape, and its remaining mass is controlled by retained-coordinate tightness. A proper positive count therefore has localized mass bounded away from zero along a subsequence. We fix this count and one choice of retained labels, using antisymmetry to identify all choices of equal size.

Normalize the squared slice norms as weights on the discarded variables. With these weights, the mean squared Laplacian per unit norm is bounded, the mean excess per unit norm tends to zero, and the mean position tail tends to zero as the tail radius grows. By taking a subsequence and increasing radii \(M_i\), select one nonzero slice \(t_j\) at each index whose normalized squared Laplacian is bounded by a common \(C\), whose normalized excess is at most \(C/(j+1)\), and whose normalized mass outside the configuration ball \(B_{M_i}\) is at most \(C/(i+1)\) for every \(i\le j\). To see that these conditions can be imposed together, make the weighted mean tail at radius \(M_i\) summable after multiplication by \(i+1\), and make the mean excess at index \(j\) of order \((j+1)^{-1}\). The sum of the correspondingly weighted nonnegative quantities and the squared Laplacian has bounded mean, so some slice has bounded sum. Divide it by its norm. The normalized slices retain the zero and the same smaller count.

Local Rellich compactness and the position tails give a strongly convergent \(L^2\) subsequence; bounded \(H^2\) gives a weak \(H^2\) limit of norm one. The Coulomb energy is lower semicontinuous on this bounded sequence (the potential terms converge by Hardy's inequality and strong \(L^2\) convergence). Its limit has zero excess, hence is a ground vector of energy \(E\). Finally, for the first-coordinate Fourier cutoff \(P_L\) to \(|p_1|\le L\) and point evaluation \(T_c\), with the other coordinates and spin retained,
\[
 \|T_cP_L f\|^2\le CL^3\|f\|^2,\qquad
 \|T_c(1-P_L)f\|^2\le CL^{-1}\|\Delta_{x_1}f\|^2.
\]
These estimates follow by Cauchy--Schwarz in momentum and are uniform in \(c\). First take the strong \(L^2\) limit for fixed \(L\), then let \(L\to\infty\). The zero is preserved, as required.

\textbf{Positivity.} Fix a point \(c\) and suppose an actual ground vector has zero density there. Choose the least positive count \(n\) with such a vector \(\Psi\). The one-electron scalar positivity argument and the two-electron singlet argument exclude the first two counts, also at attainment without strict binding. If \(\Psi\) does not decay exponentially, multiply it by \(\exp F_j\), where \(F_j=\sqrt{1+|X|^2}/j\) is smoothly capped at a radius chosen so that the weighted norm exceeds \(j\). The first and second derivatives of \(F_j\) are \(O(1/j)\). The normalized products \(u_j\) have the same slice zero and lose all their mass on every bounded set (hence tend weakly to zero), because the exponential weight stays bounded there while the norm of the weighted vector exceeds \(j\). They have energy excess \(\|\nabla F_ju_j\|^2/2\). Hardy's inequality bounds their \(H^1\) norms. The product equation
\[
 (H_n-E_n)u_j=-\nabla F_j\cdot\nabla u_j+
 \tfrac12(|\nabla F_j|^2-\Delta F_j)u_j
\]
bounds their \(H^2\) norms by graph equivalence for the Coulomb Hamiltonian. The preceding minimizing-sequence argument gives an actual ground vector of smaller count with zero density at \(c\), contradicting minimality. Therefore the least counterexample decays exponentially.

The zero at \(c\) gives a probability \(o(t^3)\) of finding any tagged electron within distance \(t\) of \(c\), by continuity of the density. A localized eigenstate of at least three electrons cannot vanish at \(c\) in this sense if some nucleus is not at \(c\). This is the descent argument of the companion article (Amin 2027a, Lemma F.7 and Section F.2.3), whose hypothesis is an exponentially decaying eigenstate, not a strictly bound ground state. For clarity, take its escape data (Theorem~B.1 of that article). The case in which all electrons leave is excluded by Theorem~C.8; if at least three stay, Lemma~B.6 gives an exponentially decaying eigenstate of the smaller count with the same zero. Induction gives a localized eigenstate of at least three electrons with escape data in which one or two electrons stay. Proposition D.15 supplies a formal solution at a negative one-electron level, and Theorem E.4 carries its zero through derivative chains and projections to all levels. With \(c\) translated to the origin, Theorem F.1 excludes this if some nucleus is away from the origin. None of these steps requires an ionization gap for the initial eigenstate or the smaller localized states.

It remains only to exclude a zero at the nucleus of a molecule consisting of exactly one nucleus. In that case translate all electron coordinates by \(t\omega\), writing the translated vector as \(\Psi_{t\omega}\). Let \(q\) be the nonnegative excess form \(H_n-E_n\) on antisymmetric functions. Newton's spherical averaging identity gives
\[
 \frac1{4\pi}\int_{S^2}q(\Psi_{t\omega}-\Psi)\,d\omega=
 Z_1\int (|x-c|^{-1}-t^{-1})_+\rho_\Psi(x)\,dx=o(t^2).
\]
Only the nuclear attraction changes under translation. The last estimate follows from continuity and \(\rho_\Psi(c)=0\). Divide by \(t^2\) and use the \(H^1\) convergence of translation difference quotients, since \(\Psi\in H^2\). Each total derivative \(\sum_j\partial_{x_{j,i}}\Psi\) must have zero excess and hence lie in the ground kernel. Commuting the total derivative with the ground equation away from nuclear and electron--electron coalescences gives the vector equation
\[
 \left(\sum_j\frac{x_j-c}{|x_j-c|^3}\right)\Psi=0.
\]
For fixed remaining positions the first summand is injective in \(x_1\ne c\), so the vector multiplier vanishes only on a null set. This contradicts normalization.

\textbf{The density of an attained ensemble.} At each positive-weight count the conditional matrix is a ground matrix: replacing it by a lower-energy matrix of the same count otherwise lowers the total energy. All attained counts are bounded as shown above. At each fixed count the ground vectors have a common \(H^2\) bound by the Coulomb graph norm estimate. Regard each vector as a Hilbert-valued function of one electron coordinate. The embedding \(H^2(B;Y)\subset C(B;Y)\) and the bound \(\nabla f\in L^4(B;Y)\) imply
\[
 \|\|f\|_Y^2\|_{W^{2,2}(B)}\le C_B\|f\|_{H^2(B;Y)}^2 .
\]
Thus the weighted series converges in \(W^{2,2}\) on every ball even for an infinite-dimensional ground eigenspace. The stronger local estimates of the integer companion proof also apply without an ionization gap: for a fixed count all ground components solve the same eigenvalue equation. Collect the weighted components into the Hilbert-valued vector \(U=(\sqrt{p_i}\,\Psi_i)_i\). The common Coulomb equation and the uniform sector graph bound place \(U\) in \(H^2\) with Laplacian \(2(W_n-E_n)U\), with \(W_n\) the full Coulomb multiplication term in (1). The density estimates in Section~A.3 of the companion article (Amin 2027a, the proof of Proposition A.6) use just this common eigenvalue equation and finite norm, not decay or finite multiplicity. The \(H^2\) estimate, the ball bounds and local derivative estimates are thus unchanged when the sum of components is countable. They give local Lipschitz continuity, smoothness off the nuclei and local boundedness of \(\Delta\rho+4V\rho\) for a sector density. These estimates pass through the finite sum over counts. In particular positivity and the nuclear attraction \(V\ge0\) give \(\Delta\rho\le C_K\rho\) on every compact set. The total density is continuous and positive, because at least one positive count occurs. Its mass is \(N\) and the interacting kinetic energy bounds \(\tfrac12\int|\nabla\sqrt\rho|^2\).

\textbf{Representation.} The density just obtained has precisely the hypotheses of B.2, including finite Fisher energy. That construction yields a semibounded closable energy form and a least-kinetic ground matrix. The density has the same local Lipschitz, smoothness and signed curvature bounds used in B.6, so the potential is \(-V\) plus a locally bounded remainder and is smooth away from the nuclei. In particular it lies in \(L^2_{\rm loc}\). For this class of potentials, semiboundedness on smooth compactly supported tests implies closability: shift the form to be positive and complete the test space in its form norm. If a form-Cauchy sequence tends to zero in \(L^2\), its shifted form pairing with every test tends to zero, by integration by parts and \((-\Delta/2+v)f\in L^2\) for each test \(f\). The limit is orthogonal to a dense subspace of the completion, hence is zero in the form norm. This also identifies every locally square-integrable semibounded competitor as a member of \(\mathcal C\). Section~B.3 realizes the occupations by adjacent-count determinants, and the cutoff comparison and common occupied-block argument of B.4 give uniqueness throughout \(\mathcal C\). No decay rate or gap at threshold is used.

\needspace{10\baselineskip}\section{Appendix C: The stretched trimer}\label{app-C}

\textbf{Main statement.} Three unit protons are fixed at the corners of an equilateral triangle of side \(D\). There are \(D_0<\infty\) and \(0<t_0<1\) such that for every \(D>D_0\) and \(0<t<t_0\) the density
\[
 \rho_t=(1-t)\rho_3+t\rho_2
\]
belongs to a ground ensemble at the mean \(3-t\), and no real local potential \(v\) that satisfies the form bound (14) has a minimizing one-body matrix \(0\le\gamma\le2\) of trace \(3-t\) with this density. Here \(\rho_3\) is the density of the real ground state of three electrons with \(M_S=1/2\) that is even under the mirror interchanging two of the protons, and \(\rho_2\) is the density of the ground singlet of two electrons. For each \(D\) this pair is chosen once, before \(t\) varies.

This appendix proves the first assertion and the properties of the two states that lead to the second. Appendix~D completes the proof.

\textbf{Outline of the proof.} At large separation the three electrons are almost independent, and their ground states are found by counting the ways in which three electrons occupy three atoms (Section~C.1). The splitting of these levels is exponentially small and is invisible to estimates with polynomial errors, so a matrix element of the semigroup is compared at two times instead. The amplitude for removing one electron is then compared with three hydrogen waves, first up to a large finite sphere (Section~C.2) and then to infinity, where the three waves cancel along a surface (Section~C.3). Section~C.4 computes the kinetic cost of two arrangements of the orbitals on the bridges between the atoms. Section~C.5 shows that the ground ensemble mixes the two chosen states, and Section~C.6 that the density of the ion decays faster. Section~C.7 combines these facts: a representing potential would have an occupied orbital that is odd under the mirror.

Energies in Appendices~C and D are electronic and omit the repulsion of the nuclei. The kinetic operator is \(-\Delta/2\), each electron has two spin states, and \(E_j\) is the least energy of \(j\) electrons, with \(E_0=0\) and \(I_j=E_{j-1}-E_j\). Constants \(C,c>0\) may change from line to line. They do not depend on \(D\) unless the notation shows it.

\subsection{C.1\enspace The low levels and the ground states}

\textbf{Six low levels.} We first ignore the statistics of the electrons. Let \(L=\sqrt D\). We cut the hydrogen \(1s\) orbital at each proton off smoothly between \(L/2\) and \(L\), with the inner function of a smooth quadratic partition of unity, and normalize it. Let \(J\) map the standard basis of \(\mathbb C^6\) to the six products of three such orbitals on distinct centers. Their supports are disjoint.

For three electrons the energy of each product is \(\bar E+O(e^{-cL})\) with \(\bar E=-3/2-3/D\), because disjoint spherical charges interact as if they were concentrated at their centers. For the two electrons of the ion the corresponding energy is \(-1-3/D+O(e^{-cL})\). The products are approximate eigenvectors with a residual of norm \(O(D^{-2})\). This follows from Taylor's inequality for the distant potentials and the bounded first moments of the orbitals, up to the exponentially small errors of the cutoff.

On the orthogonal complement of the products the energy is higher by a fixed amount. To see this, we localize every electron near one of the protons or outside all of them. An electron outside loses at least \(1/2-O(1/L)\) against its atomic energy. If the three electrons are near distinct protons, orthogonality to the products costs at least the excitation energy \(3/8\) of hydrogen. If two electrons are near the same proton, we keep their repulsion and drop all others. Two hydrogen atoms with a common nucleus and this repulsion have a strictly positive excess energy: a normalized minimizing sequence with vanishing excess would converge, up to a phase, to the product of the two atomic ground states, where the repulsion, even truncated at one, is strictly positive. The attraction of distant protons and the errors of the partition are \(O(1/D+1/L^2)\) for electrons near a proton.

By the min-max principle and the Schur complement there are therefore exactly six levels near \(\bar E\), counted with multiplicity, and they lie at \(\bar E+O(D^{-4})\). If \(P\) is the projection onto them, then \((1-P)J=O(D^{-2})\) in the graph norm. By Hardy's inequality and interpolation the graph norm is equivalent to the norm of \(H^2\), uniformly in \(D\). The same statements hold for the two electrons of the ion.

\textbf{Their symmetry.} For three electrons the products correspond to the bijections from electrons to protons. The symmetries of the triangle act on them from the left and the permutations of the electrons from the right, and the projection \(P\) followed by polar normalization respects both actions. The six-dimensional space therefore splits into three blocks: trivial for both groups, alternating for both, and standard for both. Each occurs once. We write their energies as \(E_s\), \(E_s+a\), and \(E_s+b\). The heat semigroup improves positivity, so the trivial block is the lowest. Let \(M(u)=J^*e^{-u(H-E_s)}J\). On the three blocks it has the values
\[
 m_i(u)=A_i e^{-u\Delta_i}+O(e^{-cu}),\qquad
 A_i=1+O(D^{-4}),\qquad \Delta_i=0,a,b\quad\text{for}\quad i=s,a,b .
\]
The character of the standard representation at a three-cycle is \(-1\). The matrix element of \(M(u)\) between a product and its image under a three-cycle is therefore \((m_s+m_a-2m_b)/6\).

\textbf{An upper bound for the three-cycle.} Let \(u=MD\) with a fixed \(M\) so large that \(cM>4\). We show that at both times \(u\) and \(2u\) this matrix element is at most \(e^{-3D+O_M(\sqrt D)}\) in absolute value. Under a three-cycle every electron moves from one proton to another. For each electron we choose a bounded function with Lipschitz constant one that is constant on the balls of radius \(2L\) about the protons and rises by \(D-4L\) from the initial to the final proton; at the third proton it has its initial value, and it is extended by the distance. Let \(B\) be the sum of the three functions. We localize once more, with transitions inside the balls where \(B\) is constant. Near a proton the hydrogen bound applies and \(B\) has no gradient. Elsewhere the gradient costs at most \(1/2\) per electron, and the attraction is \(O(1/L)\). Without the repulsion this gives \(H-E_s-|\nabla B|^2/2\ge-C/L\), also where several electrons are near one proton. Differentiating the squared norm shows that the semigroup conjugated by \(e^B\) has norm at most \(e^{Cu/L}\), and the bound follows because \(B\) rises by \(3(D-4L)\).

\textbf{A lower bound for the splitting.} Let \(h>0\) be the normalized state of the trivial block and \(k\) the real normalized state of the alternating block. Let \(K_D\) be the kernel of \(e^{-D(H-E_s)}\). Expanding the square gives
\[
 1-e^{-Da}=\tfrac12\int h(X)K_D(X,Y)h(Y)
       \left|\frac{k(X)}{h(X)}-\frac{k(Y)}{h(Y)}\right|^2dX\,dY .
\]
We restrict \(X\) and \(Y\) to two products of fixed boxes near the three protons, away from the nuclei and from collisions, that differ by the exchange of two electrons and have the same box for the third. In \(L^2\) the states \(h\) and \(k\) are close to combinations of the products with equal coefficients, up to the alternating sign. Interior elliptic estimates on slightly larger boxes without collisions make this approximation uniform. On the boxes \(h\) therefore has a uniform positive lower bound, and the ranges of the two quotients are separated.

It remains to bound the kernel from below, up to powers of \(D\). We confine the third electron to the ball of radius \(L\) about its proton. Its Dirichlet kernel, integrated between the two identical boxes, is at least \(ce^{D(1/2-O(e^{-cL}))}\): the cutoff orbital bounds its lowest level, and the atomic gap gives the lowest state a nonzero overlap with the box. All other attractions are discarded. The two moving electrons contribute free kernels with fixed distances \(D+O(1)\) between their endpoints, which give the factor \(D^{-3}e^{-D+O(1)}\).

The repulsion costs only a power of \(D\). At the time \(s\) the displacement between the two moving electrons, conditioned on their endpoints, is Gaussian with variance \(2s(1-s/D)\) in each coordinate and a mean of length at least \(|D-2s|-O(1)\). By the formula for radial shells, the mean of its inverse length is at most the inverse of the length of the mean, and also at most a constant times the inverse standard deviation. We use the second bound in the interval \(|s-D/2|\le\sqrt D\) and the first outside it, and the integral over \(s\) is \(O(\log D)\). The mean path of each moving electron runs along the straight segment between its endpoints, which has a distance of order \(D\) from every allowed position of the third electron; the corresponding repulsion contributes \(O(1)\) after integration. By Jensen's inequality, conditional on the path of the third electron, and the Feynman--Kac formula, the repulsion therefore leaves a factor of at least \(D^{-C}\).

The shift of the energy contributes \(e^{-3D/2+O(1)}\). Altogether, \(a\ge D^{-C}e^{-2D}\) with a larger constant \(C\).

\textbf{The order of the levels.} We subtract the two estimates for the three-cycle at the times \(u\) and \(2u\). The contribution of the trivial block cancels exactly, and
\[
 A_a e^{-ua}(1-e^{-ua})-2A_b e^{-ub}(1-e^{-ub})
       =O(e^{-3D+O_M(\sqrt D)}+e^{-cu}).
\]
Since \(u(a+b)=O(D^{-3})\), the first term is \((1+o(1))ua\), and by the lower bound for \(a\) it dominates the error. Hence \(2b/a\to1\), and in particular \(b<a\) for large \(D\).

\textbf{The ground states.} A quartet has a symmetric spin state and therefore an alternating spatial state, with the energy \(E_s+a\). The trivial block cannot be combined with three spins of two states each to give an antisymmetric wavefunction. A doublet with fixed \(M_S=1/2\) combines the two-dimensional spin space with the standard representation of the electron permutations, in exactly one antisymmetric way. What remains is the standard representation of the triangle, at the energy \(E_s+b\) below the quartet. For three electrons the ground space with \(M_S=1/2\) is therefore two-dimensional, with one state even and one odd under the mirror. We use the even one. For the ion only its unique positive spatial ground state is needed, whose spin state is the singlet.

\subsection{C.2\enspace The removal amplitude inside a large sphere}

On the bridges between the atoms the density is exponentially small, and an absolute error can exceed it. We therefore compare the removal amplitude with its model relative to the size of the model, first inside the sphere of radius \(R_*=D^{3/2}\).

\textbf{The model.} Coordinates are centered at the center of the triangle, with \(R_1=(D/\sqrt3,0,0)\) and the protons 2 and 3 related by the reflection in \(y=0\), proton 2 at positive \(y\). Let
\[
 \begin{gathered}
 I=I_3=\tfrac12+O(D^{-4}),\qquad \kappa=\sqrt{2I},\qquad p=\tfrac1\kappa-1,\\
 r_i=|x-R_i|,\qquad d=\min_ir_i,\qquad S_i=e^{-\kappa r_i}r_i^p,\qquad S=\sum_iS_i .
 \end{gathered}
\]
Let \(\Psi\) be the even ground state, and let \(F=\sqrt3\,\Psi(x,\cdot)\) be its removal amplitude, with all spin components, so that \(\rho_3=\|F\|^2\). It solves
\[
 \mathscr H F=0,\qquad \mathscr H=-\tfrac12\Delta_x+I+H_2-E_2
                    -\sum_i\frac1{r_i}+W_x,\qquad W_x=\sum_{j=1}^2\frac1{|x-y_j|},
\]
where \(y_1\) and \(y_2\) are the positions of the other two electrons. Near the atoms, \(\Psi\) is a combination of three states, in which the electron with spin down sits at proton 1, 2, or 3 and the electrons are created in the order of the protons. A reflection reverses the order of protons 2 and 3 and so contributes a sign. The coefficients of the even state are therefore \((0,1,-1)/\sqrt2\). The model of the removal amplitude is
\[
 F_0=\frac1{\sqrt\pi}\sum_iS_iu_i ,
\]
where \(u_i\) is the normalized state that remains when the electron at proton \(i\) is removed, including the spin of the removed electron and the sign from its position in the order. States with vacancies at different protons are orthogonal.

By Section~C.1 and the embedding of \(H^2\) in the continuous functions of \(x\), with values in \(L^2\) of the other variables, \(F\) differs by \(O(D^{-2})\) from the amplitude built with the cutoff orbitals. At \(d=\log D\) the replacement of that amplitude by \(F_0\) adds only \(o(D^{-2})\), because \(p\) and \(\kappa-1\) are \(O(D^{-4})\) and the contributions of the other protons are exponentially small.

\textbf{A lower bound for the other electrons.} For \(d\ge\log D\) the operator \(\mathscr H+\frac12\Delta_x\) is at least \(I-1/d-C/d^2\). We first show this on the low levels of the ion. They are spanned by the polar images of the ordered products of Section~C.1, and each image has a bounded first moment about its protons. Where \(\max|y_j|\le4D\), the error of the products contributes \(O(D)\,O(D^{-2})\) to this moment. Farther out, an electron at a distance greater than \(s\) from every proton loses a fixed energy against the ion, since the other electron has at least the energy \(-1/2-o(1)\). The cutoff identity then bounds the squared tail beyond \(2s\) by \(C/s^2\) times the squared tail beyond \(s\). Iteration gives decay faster than every power, uniformly in \(D\), and with Hardy's inequality the same holds for the gradients. This works for each electron separately and for all six low vectors.

We replace each repulsion from below by \(\min(1/d,1/|x-y|)\), which has Lipschitz constant \(d^{-2}\) in \(y\). On a low basis vector the sum of the two differs in norm by \(O(d^{-2})\) from the inverse distances to the two occupied protons, which cancel two of the three attractions. The attraction of the vacant proton remains, and it is at most \(1/d\). The coupling between the low levels and their complement is \(O(d^{-2})\), and the complement has a fixed gap and loses at most \(3/d\). Completing the square proves the lower bound on the whole space, and hence on the antisymmetric states.

\textbf{The residual of the model.} In \(\mathscr HF_0\) we use the full repulsion. For each of the other electrons we separate the configurations in which it is closer to its proton than half the distance from that proton to \(x\). There the first moment suffices. On the remaining configurations Hardy's inequality with its center at \(x\) and the exponential decay of the atomic gradients suffice. Including the residual of the ionic products and the term \(-p(p+1)S_i/(2r_i^2)\), this gives \(\|\mathscr HF_0\|\le C(d^{-2}+D^{-2})S\).

\textbf{The comparison.} Differentiating \((\|f\|^2+\epsilon^2)^{1/2}\) and passing to the limit \(\epsilon\to0\) turns these bounds into an inequality for a scalar function:
\[
 L_d\|F-F_0\|\le C(d^{-2}+D^{-2})S,\qquad L_d=-\tfrac12\Delta+I-\frac1d-\frac C{d^2} .
\]
We look for a function that reverses it. For a radial function \(g(r_i)\) about proton \(i\), the quotient of \(L_d(gS_i)\) and \(S_i\) is
\[
 -\tfrac12g''+\Bigl(\kappa-\frac{p+1}{r_i}\Bigr)g'
 +\Bigl(\frac1{r_i}-\frac1d-\frac C{d^2}-\frac{p(p+1)}{2r_i^2}\Bigr)g .
\]
Let \(g(r)=2/\log D-1/r+r/D^2\). At the nearest proton the derivative of \(g\) alone contributes at least \(c(d^{-2}+D^{-2})S\). Since \(|1/r_i-1/d|\le(r_i-d)/d^2\) and \(\sum_i(1+r_i-d)^kS_i\le C_kS\), the terms of the wrong sign add up to at most \(CS\bigl[(\log D)^{-1}+(d+1)/D^2\bigr]/d^2\), which is smaller for large \(D\). A fixed multiple of \(\sum_ig(r_i)S_i\) therefore reverses the inequality and also exceeds the error \(O(D^{-2})\) at \(d=\log D\). We test the positive part of the difference, which belongs to \(H^1_0\) of the exterior region because both functions are in \(H^1\) and are ordered at its inner boundary. The coefficient of order zero is positive there, so the positive part vanishes, and no condition at infinity is needed. The result is
\[
 \|F-F_0\|\le C\Bigl(\frac1{\log D}+D^{-1/2}\Bigr)S,\qquad
 d\ge\log D,\quad |x|\le R_* . \tag{C.1}
\]
For \(d\le\log D\) the absolute error \(O(D^{-2})\) is already sufficient. The comparison covers the bridges and a sphere around the molecule, and it never divides by the small splittings of the ion.

\subsection{C.3\enspace The surface where the three waves cancel}

Let \(\phi\) be the normalized, positive spatial ground state of the ion, which is isolated and simple. The projection of \(F\) onto the singlet with this spatial state has only a component with spin up for the removed electron, because \(M_S=1/2\). We write \(b=\langle\phi,F\rangle\) for it, \(r=|x|\), and \(\epsilon_D=1/\log D+D^{-1/2}\).

\textbf{On the sphere \(r=R_*\).} By (C.1),
\[
 \|F\|\le CS,\qquad |b-b_*|\le C\epsilon_D S,\qquad
 b_*=\sum_i c_i S_i .
\]
The coefficients \(c_i\) follow from the model. By Section~C.1 and positivity, \(\phi\) is within \(O(D^{-2})\) of the normalized sum, with equal coefficients, of the products with one vacant proton. Contracting the other two spins of \(F_0\) with the singlet, and including the sign of the removal, gives the cyclic differences of the coefficients \((0,1,-1)/\sqrt2\). Hence \((c_1,c_2,c_3)\) is a fixed nonzero multiple of \((1,-\frac12,-\frac12)\).

\textbf{From the sphere to infinity.} For \(r\ge R_*\) the attraction of the three protons differs from \(3/r\) by \(O(D/r^2)\), and
\[
 \Bigl\|\Bigl(W_x-\frac2r\Bigr)\phi\Bigr\|\le \frac{CD}{r^2}.
\]
To prove the second bound, we use the tail estimate of Section~C.2 outside \(2D\), where a distant electron loses a fixed energy. A cutoff that vanishes inside \(r/4\) and equals one beyond \(r/2\) gives the recursive estimate at these radii. Since \(r\ge D^{3/2}\), any fixed number of dyadic steps is available for large \(D\), and the tail, with its gradient, is smaller than any given inverse power of \(r\) needed here. Inside \(4D\) the first moment is \(O(D)\). Outside, summation over dyadic shells and the tail estimate, iterated twice beyond \(8D\), bound it by the same order. Hardy's inequality with its center at \(x\) controls the singularity of \(W_x\) on the tail.

With the repulsion cut off at \(2/r\), the argument of Section~C.2 applies to all low levels of the ion, with the error \(O(D/r^2)\). After completing the square, \(\mathscr H+\frac12\Delta_x\ge I-1/r-CD/r^2\). No upper bound for the full repulsion is needed. We compare \(\|F\|\) with the function
\[
 S\,g(r),\qquad g=A+BD\Bigl(\frac1{R_*}-\frac1r\Bigr).
\]
Since \(\Delta g=0\), the derivative of \(g\) enters only through a cross term, whose quotient with \(S_i\) is \(BDr^{-2}(\kappa-p/r_i)\nabla r\cdot\nabla r_i\ge cBD/r^2\). The other errors are at most \(CDg/r^2\). We choose \(A\) to satisfy the condition on the sphere, then \(B\) large, and then \(D\) large. Since \(D/R_*\to0\), the comparison holds, and \(\|F\|\le CS\) everywhere outside \(R_*\). The same function controls an additional source of size \(CDS/r^2\).

In the projection onto \(\phi\) the energy of the ion cancels exactly, and the bounds for \(F\) and \(W_x\phi\) give
\[
 \Bigl|\Bigl(-\tfrac12\Delta+I-\frac1r\Bigr)(b-b_*)\Bigr|\le \frac{CDS}{r^2} .
\]
The functions \(S_i\) contribute only an error of the same size. The comparison with \(A=C\epsilon_D\) now gives \(|b-b_*|\le C\epsilon_D S\) for all \(r\ge R_*\).

\textbf{The dependence on the angle.} Let \(w=e^{-\kappa r}r^p\) and \(Y=D^2/r\), and let \(\omega=x/r\). Near the perpendicular axis we use the angular coordinates \((\xi,\zeta)=D(\omega_x,\omega_y)\) with \(\omega_z>0\), and we measure angular distances on a sphere of radius \(D\). For bounded \((\xi,\zeta)\) and \(0<Y\le1\) the quotient \(S/w\) is bounded. We divide the last equation by \(w\) and multiply it by \(-2r^2/D^2\). For \(E=(b-b_*)/w\) this gives
\[
 |E|\le C\epsilon_D,\qquad
 |\mathcal M E|\le \frac CD,\qquad
 \mathcal M=\frac{Y^2}{D^2}\partial_{YY}+
 \Bigl(2\kappa-\frac{2pY}{D^2}\Bigr)\partial_Y+\Delta_{\mathbb S_D^2},
\]
after the term \(p(p+1)E/D^2\) has been moved to the right side.

The function \(E\) is also Lipschitz in the angles, with a constant \(O(\epsilon_D)\). We prove this by reflection. For two nearby angular points we reflect across the great circle that bisects the segment between them. On the positive half of the unit ball about their midpoint, let \(s\) be the distance to the bisector and \(\sigma\) the distance to the midpoint. For \(Y_0\le\frac12\) we compare both signs of the difference between \(E\) and its reflection with
\[
 A(s-s^2/2)+K\bigl[\sigma^2+4(Y-Y_0)^2\bigr]+\frac\eta Y .
\]
Here \(\Delta s\le0\), \(\Delta\sigma^2\le4\), and \(\mathcal M(1/Y)\le0\) for large \(D\). With \(K=2\|E\|_\infty\) and \(A\) a sufficiently large multiple of \(K+C/D\), this function pays for the source of the difference, is nonnegative on the bisector, and dominates the difference on the lateral boundary and at \(Y=1\). We truncate near \(Y=0\) and then let \(\eta\to0\). At the two given points \(s=\sigma\) is half their distance, and the Lipschitz bound follows. No derivative at \(Y=0\) has been assumed, and interior regularity follows from the locally bounded right side.

\textbf{The zero.} Taylor's formula gives, together with one derivative in \((\xi,\zeta)\),
\[
 \frac{S_i}w=e^{-\kappa Y/6}\exp\Bigl(\frac\kappa D\,R_i\cdot(\xi,\zeta,0)\Bigr)
        \bigl(1+O(D^{-2})\bigr).
\]
The common factor \(e^{-\kappa Y/6}\) matters at distances of order \(D^2\) and does not affect the zeros. Up to this factor and a constant, \(b_*/w\) is
\[
 e^{\kappa\xi/\sqrt3}-e^{-\kappa\xi/(2\sqrt3)}\cosh\frac{\kappa\zeta}2 .
\]
For \(\kappa=1\) and \(\zeta=1\) this has a simple zero in \(\xi\). We take a small fixed rectangle around it, on whose two sides of constant \(\xi\) the function has opposite signs. After a choice of sign, its derivative in \(\xi\) has a positive lower bound there. By the Lipschitz bound for \(E\) the same holds for \(b/w\) when \(D\) is large. For every \(r\ge2D^2\) and every \(\zeta\) in the rectangle, \(b/w\) therefore has exactly one zero in \(\xi\), strictly inside the half-space \(y>0\).

\textbf{The excited states of the ion.} For a fixed molecule we also need the other components of \(F\). Constants with the index \(D\) may depend on the molecule. Let \(Q\) be the projection that removes the singlet ground state of the ion, and let \(\delta>0\) be the energy gap of the ion, which may be tiny. For large \(r\) the operator \(Q(\mathscr H+\frac12\Delta_x)Q\) is at least \(I+\delta/2\), because the repulsion is positive. The source \(QW_x\phi\,b\) is at most \(C_Dw/r^2\). We compare \(\|QF\|\) with a constant times \(w/r^2\), for which the gap \(\delta/2\) provides the leading term, and match on an inner sphere. The result is \(\|QF\|\le C_D w/r^2\).

\subsection{C.4\enspace The cost of two arrangements}

We compare the kinetic energies of two arrangements of the orbitals for the density \(\rho_3\), as the side of the triangle grows. The comparison needs neither continuity of the potential in the density nor a bound on the number of occupied orbitals.

As in Section~4.3, a real one-body matrix with density \(\rho_3\) is described by a field of unit vectors \(U(x)\) in a real Hilbert space: the occupied orbitals with the square roots of their occupations are the components of \(\sqrt{\rho_3}\,U\). Its kinetic energy exceeds \(\frac12\int|\nabla\sqrt{\rho_3}|^2\) by \(\frac12\int\rho_3|\nabla U|^2\). Its occupations are the eigenvalues of \(\int\rho_3U\otimes U\), because this operator and the matrix are the two products of the same Hilbert--Schmidt map and its adjoint. The occupation limit is therefore \(\int\rho_3U\otimes U\le2\).

Near the three protons \(U\) is nearly constant. The cost lies on the bridges, and its natural unit is \(De^{-D}/2\).

\medskip\noindent \textbf{Lemma C.1.} As \(D\to\infty\):

(a) There is a field \(U_*\) of unit vectors in \(\mathbb R^3\) with
\[
 \int\rho_3U_*\otimes U_*\le1.98+o(1),\qquad
 \int\rho_3|\nabla U_*|^2\le(4.657+o(1))\,\frac{De^{-D}}2 .
\]

(b) Let \(U\) be a field of unit vectors in a real Hilbert space, locally in \(H^1\) away from the nuclei and even under the mirror, with \(\int\rho_3U\otimes U\le2+o(1)\). Then
\[
 \int\rho_3|\nabla U|^2\ge\Bigl(\frac{16}\pi-o(1)\Bigr)\frac{De^{-D}}2,\qquad \frac{16}\pi>5.09 .
\]

\smallskip\noindent \emph{Proof of (a).} Let \(b_1,b_2,b_3\) be unit vectors with the common overlap \(c=0.49\), and let \(U_*\) be \(\sum_ie^{-r_i}b_i\) divided by its norm. The density concentrates at the protons, each of which carries a mass that tends to one. The operator \(\int\rho_3U_*\otimes U_*\) therefore tends to \(\sum_ib_i\otimes b_i\), whose largest eigenvalue is \(1+2c=1.98\).

On the bridge between two protons, let \(l\) be the displacement from its midpoint along the bridge and \(\sqrt D\,u\) the transverse displacement. The distances to the two protons are \(D/2\pm l+|u|^2+o(1)\), and the third proton is much farther. By (C.1) and the orthogonality of the states \(u_i\), uniformly for bounded \(l\) and \(u\),
\[
 \rho_3\sim \pi^{-1}e^{-D-2|u|^2}\,2\cosh(2l),\qquad
 |\nabla U_*|^2\longrightarrow\frac{1-c^2}{(\cosh(2l)+c)^2} .
\]
To dominate the rest, let \(r_{(2)}\) be the distance to the second-nearest proton. If the logarithmic gradient of the largest term is subtracted before the normalization is differentiated, one finds \(|\nabla U_*|\le Ce^{-(r_{(2)}-d)}\) everywhere. Up to \(R_*\) it follows from Section~C.2 that \(\rho_3|\nabla U_*|^2\le Ce^{-2r_{(2)}}\). For the nearest pair, \(r_{(2)}^2=(D/2+|l|)^2+D|u|^2\), and hence \(2r_{(2)}-D\ge|l|+c_0\min(|u|^2,|u|)\) with an absolute constant \(c_0>0\). This bounds the integrand in the unit \(De^{-D}\) by an integrable function, and dominated convergence applies. Beyond \(R_*\) the density of Section~C.3 and the bounded gradient contribute a negligible amount. Since \(\int_{\mathbb R^2}e^{-2|u|^2}du=\pi/2\), the three bridges give, in the unit \(De^{-D}/2\), the limit
\[
 3(1-c^2)\int_{\mathbb R}\frac{2\cosh(2l)}{(\cosh(2l)+c)^2}\,dl
 \le3(1-c^2)\bigl[\pi-2(1-(1+c)^{-2})\bigr]<4.657 .
\]
The inequality replaces the convex function \((1+cx)^{-2}\) of \(x=\operatorname{sech}(2l)\) by its chord on \([0,1]\).

\smallskip\noindent \emph{Proof of (b).} We may assume that the integral is \(O(De^{-D})\). By Section~C.2 the density exceeds \(c_1e^{-0.61D}\) on the balls of radius \(0.30D\) about the protons. The unweighted integral of \(|\nabla U|^2\) over these balls is therefore \(O(De^{-0.39D})\). Because \(U\) is bounded, it extends in \(H^1\) across each nucleus. Poincaré's inequality on the balls and the trace inequality on disks inside them show that \(U\) is exponentially close in mean square to a constant vector \(v_i\) near proton \(i\), also on the disks \(l=\pm D/4\), \(|u|\le A\) for every fixed \(A\). These vectors can be taken as averages of \(U\), and their norms tend to one, so we normalize them. All estimates are sums over the components of \(U\) and do not depend on their number.

The density is bounded and concentrates at the protons, and hence \(\sum_iv_i\otimes v_i\le2+o(1)\). Since \(U\) is even, reflected averages give \(v_2=v_3\). Evaluating the inequality on \(v_2\) gives \(2+\langle v_1,v_2\rangle^2\le2+o(1)\), and therefore \(\langle v_1,v_2\rangle=o(1)\). The direction at proton 1 is nearly orthogonal to the common direction at the other two.

Two bridges start at proton 1. On each of them, for fixed \(u\), the Cauchy--Schwarz inequality bounds the integral of \(\rho_3|\partial_lU|^2\) over \(|l|\le D/4\) from below by the squared distance between the values of \(U\) at the two ends, divided by \(\int_{-D/4}^{D/4}dl/\rho_3\). The squared distance tends to two in the mean over the disk. The integral in the denominator, divided by \(\pi e^{D+2|u|^2}\), tends to \(\int_{\mathbb R}dl/(2\cosh(2l))=\pi/4\), uniformly for bounded \(u\); its integrand is dominated by a multiple of \(e^{-2|l|}\), because the nearest distance is at most \(D/2-|l|+2|u|^2\). The two bridges are disjoint. We integrate over the disks and let \(A\to\infty\). Each bridge contributes at least \(2\cdot\frac4{\pi^2}\cdot\frac\pi2\,De^{-D}=\frac4\pi De^{-D}\) in the limit, and the two together give \(\frac{16}\pi\) in the unit \(De^{-D}/2\).\unskip\nobreak\hfill\penalty50\hskip1em\null\nobreak\hfill\(\square\)

\subsection{C.5\enspace The ground ensemble just below three electrons}

By Section~C.1 the ground state of the ion is a singlet with a simple, positive, symmetric spatial state, both densities \(\rho_2\) and \(\rho_3\) are even under the mirror, and
\[
 E_j=-\frac j2-\frac3D+O(D^{-4})\qquad(j=2,3).
\]

\textbf{One electron.} Here \(E_1=-\frac12-\frac2D+o(\frac1D)\). We take a quadratic partition into the balls of radius \(2L\) about the protons and the region outside the balls of radius \(L\), now with \(L=D^{3/4}\) and gradients \(O(1/L)\). The error in the kinetic energy is \(O(L^{-2})\). Inside a ball the other two protons contribute \(-2/D+O(L/D^2)\), and outside all balls the attraction is \(O(1/L)\). The energy of hydrogen gives the lower bound, and its cut-off ground state gives the upper bound.

\textbf{Four or more electrons.} The product of these partitions costs \(O(j/L^2)\). Consider a term in which \(m\) electrons are outside and \(k_i\) electrons are near proton \(i\). An electron outside costs at least \(\frac14\) for large \(D\). Near proton \(i\) we keep only the repulsion within disjoint pairs, and by Section~C.1 each pair costs a fixed positive amount. The energy therefore exceeds \(-j/2\) by at least
\[
 c\Bigl(m+\sum_i\lfloor k_i/2\rfloor\Bigr)-\frac{Cj}D .
\]
The quantity in parentheses is at least \((j-3)/2\ge j/8\), and hence \(E_j+j/2\ge c'j\) with a constant \(c'>0\) for all \(j\ge4\). This argument does not use the statistics of the electrons.

\textbf{The supporting line.} It follows that
\[
 I_2=\frac12+\frac1D+o\Bigl(\frac1D\Bigr)>I_3=\frac12+O(D^{-4}),\qquad
 \sqrt{2I_2}-\sqrt{2I_3}=\frac1D+o\Bigl(\frac1D\Bigr). \tag{C.2}
\]
Consider the line of slope \(-I_3\). The number \(E_j+I_3j\) equals \(-3/D+O(D^{-4})\) at \(j=2\) and \(j=3\), is larger at \(j=0\) and \(j=1\), and is positive for \(j\ge4\). By (A.2) every ground ensemble at the mean \(3-t\) therefore has the weights \(t\) and \(1-t\) on two and three electrons, and the two chosen ground states with these weights form one. This proves the first assertion of the main statement.

\subsection{C.6\enspace The density of the ion decays faster}

Let \(F_j(x)=\sqrt j\,\Psi_j(x,\cdot)\) be the removal amplitudes of the two states, so that \(\rho_j=\|F_j\|^2\) and \(F_3\) is the function \(F\) of Sections~C.2 and C.3. Let \(V=\sum_i1/r_i\).

\textbf{On the bridges.} The other electron of the ion has at least the lowest one-electron energy, and the repulsion is positive. The inequality for norms used in Section~C.2 gives
\[
 \bigl(-\tfrac12\Delta+I_2-V\bigr)\|F_2\|\le0 .
\]
The norm \(\|F_2\|\) is bounded uniformly in \(D\) by the estimates of Sections~C.1 and C.2. With \(s=1-32/D\) we claim
\[
 \|F_2\|\le C\sum_ie^{-sr_i}\qquad(D\text{ large}). \tag{C.3}
\]
By (C.2), \(I_2-s^2/2\ge30/D\) for large \(D\). Where \(d\ge D/4\), this exceeds \(V\le12/D\). Where \(8\le d<D/4\), the term of the nearest proton has in addition the contribution \(s/d\), and \(V-s/d\) is at most \(32/(Dd)+4/D\); the terms of the other protons are smaller by factors of at most \(e^{-sD/2}\), and their negative contributions are absorbed. The sum in (C.3) therefore satisfies the opposite inequality for \(d\ge8\), where \(I_2-V\) is positive. A fixed multiple of it exceeds \(\|F_2\|\) at \(d=8\). The positive part of the difference lies in \(H^1_0\) of the exterior region and vanishes by the comparison. For \(d\le8\) the bound follows from the boundedness of \(\|F_2\|\).

\textbf{Far from the molecule.} Now \(D\) is fixed, and \(w=e^{-\kappa r}r^p\) is the function of Section~C.3, with \(\kappa=\sqrt{2I_3}\). For \(\kappa<a<\sqrt{2I_2}\) the same comparison with \(e^{-ar}\) holds beyond a sufficiently large sphere, since \(V\to0\). For \(0<b<a-\kappa\) it extends to derivatives:
\[
 \sum_{k=0}^2\|\nabla_x^k(F_2/w)\|\le C_{D,a,b}e^{-br},
 \qquad
 \sum_{k=0}^2|\nabla_x^k(t\rho_2/w^2)|\le C_{D,a,b}\,t\,e^{-2br}. \tag{C.4}
\]
Two derivatives in the angular coordinates cost at most a further factor \(C_D(1+r)^2\). Even on an angular interval of length of order \(r^{-2}\) the density of the ion, divided by \(w^2\), is therefore \(o_D(r^{-4})\). No bound relative to the vanishing function \(b\) is needed.

\textbf{Proof of the derivative bounds.} The argument also shows that \(\rho_2\) and \(\rho_3\) are in \(W^{2,\infty}_{\rm loc}\) away from the nuclei. In the configuration space of \(j\) electrons, of dimension \(m=3j\), each spin component \(u\) of the wavefunction satisfies
\[
 \sup_{B_1}(|u|+|\nabla u|)\le C\|u\|_{H^1(B_2)}
\]
on concentric balls of radius one and two. To see this, let \(P\) be the sum of minus each distance between an electron and a nucleus and half of each distance between two electrons, where each distance is unchanged below one and smoothly flattened to a constant beyond two. By the radial Laplacian in three dimensions, \(\Delta P\) differs from twice the Coulomb potential by a bounded function. By the product rule \(\Delta(e^{-P}u)\) is a combination of \(e^{-P}u\) and its first derivatives with bounded coefficients; this holds in the sense of distributions, since the second derivatives of \(P\) are locally square integrable. We cut off on nested balls and convolve with the fundamental solution of the Laplacian. The kernel and its first derivative are in \(L^{2m/(2m-1)}\) on bounded sets. By Young's inequality each step lowers the reciprocal of the integrability exponent of the function and its gradient by \(1/(2m)\), from \(1/2\) to zero in finitely many steps.

Away from collisions, let \(\ell\) be the minimum of one and all distances between electrons and nuclei and between electrons. On the ball of radius \(\ell/8\) about such a point the differentiated equation gives \(|\Delta\partial_iu|\le C\ell^{-2}\sup(|u|+|\nabla u|)\). Subtracting the Newton potential of this source on the ball, and using the gradient bound for the harmonic remainder, we obtain \(|\nabla^2u|\le C\ell^{-1}\sup(|u|+|\nabla u|)\) at the center. The wavefunction is smooth away from collisions, and since it is in \(H^2\), these classical derivatives agree almost everywhere with the weak ones.

It remains to integrate over the other electrons. Let \(x\) stay at a fixed distance from the nuclei. Each inverse square in \(\ell^{-2}\) is integrable in one three-dimensional variable, uniformly in the position of its pole, so \(\ell^{-2}\) has a bounded integral over every unit cube of the other variables. We cover their space by small cubes, apply the bound on the balls, and add the squares; the enlarged balls overlap a bounded number of times. The squared norms of the derivatives of \(F_j\) up to the second order are thus bounded by
\[
 C\int_{|x'-x|<4}\int\bigl(|\Psi_j|^2+|\nabla\Psi_j|^2\bigr).
\]
For \(j=2\) this is \(O_{D,a}(e^{-2ar})\): the scalar bound controls the mass, and the cutoff identity for the eigenfunction, with a cutoff in \(x\) on the ball of radius five, bounds the kinetic energy by the mass on that ball, after Hardy's inequality absorbs the attraction into half of the kinetic energy. The product rule now gives (C.4).

Finally, \(\rho_2>0\) away from the nuclei, because the spatial ground state of the ion is positive at configurations without collisions. Hence \(\rho_t\) has a positive lower bound on every compact set that contains no nucleus.

\subsection{C.7\enspace An odd orbital is occupied}

Suppose now that a real potential \(v\) satisfies (14) and has a minimizing one-body matrix \(\gamma\) of trace \(3-t\) with the density \(\rho_t\). By Section~D.2, \(v\) belongs to \(\mathcal C\), and its form domain is \(H^1\) with an equivalent norm. The matrix \(\gamma\) therefore has finite kinetic energy. We may take it real, by averaging it with its complex conjugate.

\textbf{The levels.} By (B.6) the matrix fills all levels of \(h_v\) below the Fermi energy twice and places the rest of its trace at the Fermi energy. Since \(2<3-t<3\), at most one level lies below the Fermi energy. We shift this energy to zero. Let \(\varphi_i\) be the real occupied eigenfunctions, \(a_i>0\) their occupations, and \(\varepsilon_i\le0\) their levels. Testing the equation of each orbital with a smooth function times this orbital, and summing, gives
\[
 \Delta\rho_t=2\sum_i a_i|\nabla\varphi_i|^2+4v\rho_t-4\sum_i a_i\varepsilon_i\varphi_i^2 .
\]
The sums converge, because the kinetic energy and \(\int|v|\rho_t\) are finite. It follows that \(v\le\Delta\rho_t/(4\rho_t)\) almost everywhere away from the nuclei, where the right side is locally bounded by Section~C.6. There the amplitude \(A=\sqrt{\rho_t}\) also satisfies \(\Delta A\ge2vA\), by the Cauchy--Schwarz inequality for the vector with the components \(\sqrt{a_i}\,\varphi_i\).

\textbf{The lowest orbital.} On the whole space, and on the half-space \(y>0\) with Dirichlet conditions, a lowest eigenfunction is simple and can be taken positive, with a positive lower bound on compact sets away from the nuclei. The positive and negative parts of a real lowest eigenfunction are again lowest eigenfunctions, unless they vanish. Since \(v\) is locally bounded above, the lower bound of Section~B.6.1 applies to each of them; its proof is local and uses only that the region, without the nuclei, is connected. The two parts have disjoint supports, so one of them vanishes, and two orthogonal eigenfunctions cannot both be positive.

The lowest level of \(h_v\) on the whole space is occupied, and it lies below zero, because a simple level at zero could hold at most two of the \(3-t\) electrons. Its orbital is filled twice, and no other orbital is. Reflection preserves the density and the kinetic energy, and hence the energy in the potential \(v\), since \(\int v\rho_t\) depends only on the density. The reflected matrix is therefore another minimizer, and its only full orbital must be the same. We subtract the reflected equation of this positive orbital from the original one and find that \(v\) is even under the mirror. Averaging \(\gamma\) with its reflection, we can choose real occupied orbitals that are even or odd.

\textbf{Why an odd orbital is necessary.} Suppose that there were minimizers without odd orbitals for arbitrarily large \(D\) and arbitrarily small \(t\). We take a sequence of them with \(D\to\infty\) and \(t\to0\). Let \(AU\) be the vector with the components \(\sqrt{a_i}\,\varphi_i\), \(\|U\|=1\). Then \(U\) is even, \(\int\rho_tU\otimes U\le2\), and twice the kinetic energy above the von Weizsäcker term is \(\int\rho_t|\nabla U|^2\). A matrix that minimizes the energy at its density also minimizes the kinetic energy, because the potential energies are equal.

The field \(U_*\) of Lemma~C.1(a) competes with \(U\). Its largest occupation in \(\rho_t\) is at most \((1-t)(1.98+o(1))+2t\), which is eventually less than two. For the ion, (C.3) and the bound for \(\nabla U_*\) give
\[
 \rho_2|\nabla U_*|^2\le C e^{-2s d} e^{-2(r_{(2)}-d)}
 \le C e^{-2s r_{(2)}} .
\]
In the coordinates of Section~C.4, where \(2r_{(2)}-D\ge|l|+c_0\min(|u|^2,|u|)\), the volume element is \(D\,dl\,du\), and \(sD=D-32\), the integral of this function is \(O(De^{-D})\). It is multiplied by \(t\to0\). By Lemma~C.1(a), twice the kinetic energy of \(U_*\) above the von Weizsäcker term is therefore at most \((4.657+o(1))De^{-D}/2\), and the minimizer has at most the same.

On the other hand \(\rho_t\ge(1-t)\rho_3\). Hence \(\int\rho_3U\otimes U\le2/(1-t)=2+o(1)\), and Lemma~C.1(b) gives
\[
 \int\rho_t|\nabla U|^2\ge(1-t)\int\rho_3|\nabla U|^2\ge\Bigl(\frac{16}\pi-o(1)\Bigr)\frac{De^{-D}}2 .
\]
Since \(16/\pi>5.09\), this is a contradiction. There are therefore \(D_0\) and \(t_0\) such that for \(D>D_0\) and \(0<t<t_0\) every minimizer, averaged as above, has an occupied odd orbital.

\textbf{The odd orbital.} The lowest level is even, so the occupied odd orbitals lie at zero. Zero is then the lowest Dirichlet level on the half-space \(y>0\), because a lower one would give, by odd extension, a second level of \(h_v\) below the Fermi energy. Its eigenfunction \(h\) is positive as above. Since \(h\) has a positive occupation, \(h\le CA\). From \(\Delta h=2vh\) and \(\Delta A\ge2vA\) we conclude that
\[
 L(h/A)\le0,\qquad L=\rho_t^{-1}\operatorname{div}(\rho_t\nabla)=\Delta+2\nabla\log A\cdot\nabla, \tag{C.5}
\]
in the weak sense in the half-space away from the nuclei.

\needspace{10\baselineskip}\section{Appendix D: The contradiction far from the molecule}\label{app-D}

\textbf{Main statement.} Let \(D>D_0\) and \(0<t<t_0\) as in Appendix~C. No real local potential that satisfies the absolute infinitesimal form bound (14) represents the density \(\rho_t\), either by a minimizing one-body matrix or by a normal Fock ground ensemble. The Lieb class \(L^{3/2}+L^\infty\) and the global Kato class \(K_3\) satisfy this bound.

\textbf{Outline of the proof.} The two removal amplitudes together form a vector whose length is the density amplitude. This vector yields a function that bounds the quotient of the odd orbital and the density amplitude from below. The odd orbital must therefore follow the density amplitude through its narrow minimum and change by a fixed factor on arcs of length of order \(1/r\). Its logarithmic gradient is large on these arcs, and a cutoff supported near the surface of the minimum turns this into a contradiction with (14). Section~D.2 treats the classes of potentials.

\subsection{D.1\enspace Comparison through the minimum}

We fix \(D\) and \(t\) and suppose that a potential \(v\) as in Section~C.7 exists, with the occupied odd orbital \(h\) of (C.5). In this section all constants may depend on the molecule, on \(t\), and on \(v\), but not on \(r\). We use the angular coordinates \((\xi,\zeta)=D(\omega_x,\omega_y)\) and the rectangle inside \(y>0\) of Section~C.3.

\textbf{The density near the surface.} Let
\[
 \mathcal F=\frac1w\bigl(\sqrt{1-t}\,F_3,\sqrt t\,F_2\bigr),\qquad
 \mathcal A=\|\mathcal F\|=\frac Aw,\qquad L_w=\Delta+2\nabla\log w\cdot\nabla ,
\]
and let \(B=b/w\) be the projection of \(F_3/w\) onto the ground state of the ion. By Section~C.3, after a choice of sign, \(|B|\le C\) and \(c\le\partial_\xi B\le C\), and for every sufficiently large \(r\) and every \(\zeta\) in a fixed interval \(B\) has one zero in the rectangle. Since \(B\) has opposite signs on its two sides of constant \(\xi\), we can choose nested smaller patches that contain these zeros with a uniform margin. The other components of \(F_3/w\) are \(O(r^{-2})\). With (C.4) this gives, uniformly on the patches,
\[
 \mathcal A\le C,\qquad \|\nabla\mathcal F\|\ge \frac cr,\qquad
 \mathcal A^2=(1-t)B^2+O(r^{-4}). \tag{D.1}
\]
The ion contributes a second component and leaves the slope of the first unchanged, up to the factor \(\sqrt{1-t}\).

\textbf{An inequality for the vector.} The two equations for the removal amplitudes give
\[
 \langle\mathcal F,L_w\mathcal F\rangle\ge -\frac{C\mathcal A^2}{r^2}. \tag{D.2}
\]
Dividing each equation by \(w\) subtracts \(\Delta w/(2w)=I_3-1/r+p(p+1)/(2r^2)\) from the operator that acts on the other electrons. For three electrons this operator is at least \(I_3-1/r-C/r^2\) by Section~C.3. For two electrons it is at least \(I_2-V\), which exceeds the subtracted function for large \(r\), because \(I_2>I_3\). In this way no quotient with \(B\) in the denominator is ever differentiated.

\textbf{A function below \(h/A\).} Let \(L\) be the operator of (C.5). In terms of \(w\) and \(\mathcal A\) it is \(L=L_w+2\nabla\log\mathcal A\cdot\nabla\). For \(0<\beta<1\) we differentiate \(\mathcal A^2=\langle\mathcal F,\mathcal F\rangle\) twice and use (D.2) and the chain rule:
\[
 L\mathcal A^\beta\ge -\frac{C\mathcal A^\beta}{r^2}+
 \beta\mathcal A^{\beta-2}\bigl(\|\nabla\mathcal F\|^2+\beta|\nabla\mathcal A|^2\bigr).
\]
This calculation is local. It takes place on compact sets, where \(\mathcal A\) is bounded below, and the second derivatives exist by Section~C.6.

Let \(\alpha\ge0\) be a smooth function of the angles that vanishes on a smaller patch around the zeros and is larger than \(1+2\sup\mathcal A^\beta\) near the sides of the larger one. We claim that
\[
 f=\Bigl(1+\bigl(1+\tfrac Kr\bigr)\mathcal A^\beta-\alpha\Bigr)_+
\]
satisfies \(Lf\ge0\) for a large constant \(K\) and all sufficiently large \(r\). The function \(\alpha\) costs at most \(C/r^2+C|\nabla\mathcal A|/(r\mathcal A)\). Absorbing the gradient into a fraction of the square leaves \(C\mathcal A^{-\beta}/r^2\), which for small \(\mathcal A\) is less than the gain \(c\mathcal A^{\beta-2}/r^2\), because \(\beta<1\). The factor \(1+K/r\) produces cross terms, which cost another fraction of the square and \(CK^2\mathcal A^\beta/r^4\), and the gain \(2K(\kappa-p/r)\mathcal A^\beta/r^2\). Where \(\mathcal A\) is bounded away from zero, this gain pays for the remaining losses if \(K\) is chosen large and then \(r\) large. The positive part is a convex function and preserves the inequality.

\textbf{The comparison.} Near the inner boundary of the region a small multiple \(\epsilon f\) lies below \(h/A\), since \(h/A\) has a positive lower bound on compact sets. Near the sides \(f\) vanishes. We test the inequality \(L(\epsilon f-h/A)\ge0\) with the positive part of \(\epsilon f-h/A\) times the square of a radial cutoff, in the divergence form with the weight \(\rho_t\). The positive part is bounded, so the error is at most a constant times \(R^{-2}\int_{R<r<2R}\rho_t\), which tends to zero. The positive part therefore has zero gradient. It vanishes near the inner boundary, and hence everywhere. On the smaller patch, where \(f\ge1\), it follows that
\[
 cA\le h\le CA
\]
almost everywhere. This is (17).

\textbf{The cost of the arcs.} At the zero of \(B\), (D.1) gives \(A\le Cw/r^2\). At the distance \(K_0/r^2\) from it in \(\xi\), the lower bound for the slope gives \(A\ge cK_0w/r^2\). By (17) and for a large constant \(K_0\), \(h\) changes by at least a factor of two between these points. The bounds (17) hold at the points themselves for almost every such arc, because \(h\) is continuous along almost every line and \(A\) is continuous. The length of the arc is at most \(CK_0/r\), and by the Cauchy--Schwarz inequality the integral of \(|\partial_{\rm arc}\log h|^2\) along it is at least \(cr\). The element of area on the sphere is at least \(cr\) times the product of the arc length and \(d\zeta\). Integrated over the interval of \(\zeta\) and over \(R<r<2R\), these arcs contribute at least \(cR^3\) to the integral of \(|\nabla\log h|^2\).

\textbf{The cutoff.} By Section~C.3, \(L_wB=O(r^{-2})\). Testing this equation with \(B\) times the square of a cutoff for a slightly larger patch and annulus gives
\[
 \int|\nabla B|^2\le CR^2
\]
on the patch and the annulus; the first-order term is integrated by parts against \(B^2\), and its divergence is \(O(1/R)\). Now let \(\chi\) be the product of a smooth cutoff for the patch and the annulus, with gradient \(O(1/R)\), and \(\psi(B/\eta)\), where \(\psi\) is smooth with compact support, equals one near zero, and \(0\le\psi\le1\). For fixed \(\eta>0\) and large \(R\), \(\chi\) equals one on the arcs, by the upper bound for the slope of \(B\). By the lower bound for this slope, the support of \(\chi\) has volume at most \(C\eta R^3\), and
\[
 \int|\nabla\chi|^2\le C(R+\eta^{-2}R^2).
\]

\textbf{The contradiction.} The function \(\chi^2/h\) is an admissible test function in the weak equation of \(h\) at the level zero, because \(h\) has a positive lower bound on compact sets and \(v\) satisfies the form bound. It gives
\[
 cR^3\le\int\chi^2|\nabla\log h|^2
 \le4\int v_+\chi^2+4\int|\nabla\chi|^2 ,
\]
which is (18). For fixed \(\epsilon\), (14) with \(f=\chi\) bounds the right side by \(C_v\eta R^3+O_\eta(R^2)\). We divide by \(R^3\) and let \(R\to\infty\) at fixed \(\eta\), which gives \(c\le C_v\eta\). Letting \(\eta\to0\) contradicts \(c>0\). The argument uses no convergence of potentials, no regularity of \(h\) at infinity, and no positive lower bound for \(|B|\). This proves the exclusion for one-body matrices.\unskip\nobreak\hfill\penalty50\hskip1em\null\nobreak\hfill\(\square\)

\subsection{D.2\enspace The classes of potentials}

\textbf{The form bound.} The bound (14) requires that for every \(\epsilon>0\) there is a finite \(C_\epsilon\) with
\[
 \int |v||f|^2\le \epsilon\|\nabla f\|_2^2+C_\epsilon\|f\|_2^2
 \qquad (f\in H^1(\mathbb R^3;\mathbb C)).
\]
It controls the absolute value of \(v\). If the kinetic energy is written with the factor \(\frac12\), the same class results, with \(\epsilon/2\) in place of \(\epsilon\).

\textbf{These potentials belong to \(\mathcal C\).} A smooth function of compact support that equals one on a given compact set shows that \(v\) is locally integrable. For some \(\epsilon<\frac12\), and after a sufficiently large constant shift, the form of the kinetic and potential energy is equivalent to the squared norm of \(H^1\). Smooth functions of compact support are dense in \(H^1\). The form is therefore bounded below and closable on them, and the domain of its closure is \(H^1\). These are the conditions that define \(\mathcal C\) in Section~1.1, and Sections~B.3 to B.5 apply to \(v\).

\textbf{The Lieb class.} Let \(v=w+z\) with \(w\in L^{3/2}\) and \(z\in L^\infty\). For \(m>0\) let \(w_m\) be the part of \(w\) where \(|w|>m\). Then \(|v|\le|w_m|+m+\|z\|_\infty\), and \(\|w_m\|_{3/2}\to0\) as \(m\to\infty\). The inequalities of Hölder and Sobolev give
\[
 \int |v||f|^2
 \le \|w_m\|_{3/2}\|f\|_6^2+(m+\|z\|_\infty)\|f\|_2^2
 \le S\|w_m\|_{3/2}\|\nabla f\|_2^2+(m+\|z\|_\infty)\|f\|_2^2 .
\]
We choose \(m\) so that \(S\|w_m\|_{3/2}\le\epsilon\). For complex functions the Sobolev inequality follows from the one for \(|f|\), because \(|\nabla|f||\le|\nabla f|\) almost everywhere.

\textbf{The global Kato class.} Let \(W=|v|\) and \(K(\delta)=\sup_x \int_{|x-y|<\delta}W(y)/|x-y|\,dy\). The potential is in the global Kato class if \(K(\delta)\to0\) as \(\delta\to0\). We fix \(\delta_0\) with \(K(\delta_0)<\infty\). Every ball of radius \(\delta_0\) then has a \(W\)-mass of at most \(\delta_0K(\delta_0)\), and in particular \(W\) is locally integrable. The operator \((-\Delta+k^2)^{-1}\) has the kernel
\[
 G_k(x,y)=\frac{e^{-k|x-y|}}{4\pi|x-y|},\qquad\text{and we define}\qquad
 s_k=\sup_x\int G_k(x,y)W(y)\,dy .
\]
We show that \(s_k\to0\) as \(k\to\infty\). For fixed \(\delta>0\) the part of the integral with \(|x-y|<\delta\) is at most \(K(\delta)/(4\pi)\). Each shell \(\delta+j\le|x-y|<\delta+j+1\) is covered by at most \(C_{\delta,\delta_0}(j+2)^3\) balls of radius \(\delta_0\). For \(k\ge1\) the rest of the integral is therefore at most a constant, which depends on \(\delta\) and \(\delta_0\), times \(e^{-k\delta}\sum_{j\ge0}(j+2)^3e^{-j}\). We choose first \(\delta\) small and then \(k\) large.

Now let \(W_m=\min(W,m)\) and \(A_k=-\Delta+k^2\). The kernel \(G_k\) is symmetric. By Schur's test on \(L^2(W_m\,dx)\), and because multiplication by \(W_m^{1/2}\) maps this space isometrically into \(L^2\),
\[
 \|W_m^{1/2}A_k^{-1}W_m^{1/2}\|\le s_k,
 \qquad\text{and hence}\qquad
 \|W_m^{1/2}A_k^{-1/2}\|^2\le s_k ,
\]
since the first operator is the product of the second with its adjoint. Applied to \(A_k^{1/2}f\), this is
\[
 \int W_m |f|^2\le s_k\bigl(\|\nabla f\|_2^2+k^2\|f\|_2^2\bigr).
\]
Monotone convergence in \(m\) gives the same bound for \(W\). With \(k\) so large that \(s_k\le\epsilon\), this is (14) with \(C_\epsilon=s_kk^2\).

\textbf{Fock ground ensembles.} Suppose that a potential \(v_0\) satisfies (14) and that one of its normal Fock ground ensembles has the density \(\rho_t\). By what we have shown, \(v_0\in\mathcal C\). Theorem~2 and the uniqueness in Section~B.5 give \(v_0=v+c\) almost everywhere, where \(v\) is the potential constructed in Section~B.2 and \(c\) is a constant. The bound (14) is unchanged by a constant, so \(v\) satisfies it as well. But \(v\) has a minimizing one-body matrix with the density \(\rho_t\), which Section~D.1 excludes. This completes the proof of Theorem~3.\unskip\nobreak\hfill\penalty50\hskip1em\null\nobreak\hfill\(\square\)

\end{document}